%% file: paper.tex
\documentclass[11pt,a4paper]{article}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,needspace}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,64,108}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{\hyperref[thm:main]{Theorem~\ref*{thm:main}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\technique}[1]{\textbf{#1}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\numberwithin{equation}{section}
\hypersetup{pdfkeywords={Multi-item auctions, revenue maximization, computational complexity, FPTAS},pdfauthor={Tingyi Lin, Yichen Shi, Hongrui Xie},pdftitle={Hardness of Approximating Optimal Revenue from One Additive Buyer}}

\begin{document}

\title{\vspace*{50pt}Hardness of Approximating Optimal Revenue\\
from One Additive Buyer}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{26pt}
\begin{abstract}
Maximizing expected revenue from one additive buyer admits an
efficient polynomial-time approximation scheme (EPTAS) for
independent item values given by finite lists~\cite{lsx26}.
We show that it admits no fully polynomial-time approximation
scheme (FPTAS) unless \(\mathrm{NP}\subseteq\mathrm{BPP}\).
This answers a question of Daskalakis, Deckelbaum, and
Tzamos~\cite{ddt14}.

The result holds even for two values per item. The seller may
offer lotteries and need only sample the delivery and payment
on each report. We encode a graph in the item distributions.
If the graph contains a clique of a given size, preventing the
buyer from hiding several high values at once costs the seller
revenue on many reports. We can detect the loss by observing
only which items the seller delivers.

The lower bound survives inverse-polynomial errors in incentives.
For any fixed number of values per item we give a scheme whose
cost of accuracy is a single exponential in a power of the
reciprocal loss. Under a stronger randomized time assumption,
some positive power is necessary at infinitely many precisions.
\par
\end{abstract}

\section{Introduction}\label{sec:introduction}

A bookseller has a hundred books. Each is worth zero or one dollar
to Alice, independently and with equal probabilities. Alice is an
additive buyer, meaning that she values a collection at the sum
of the values of its books.
The seller sends Alice the books she says are worth a dollar and
charges a dollar apiece. Alice can do no better than to tell the
truth. The seller earns \$50 in expectation, the entire expected
value of the books. There are \(2^{100}\) possible orders.
Filling one takes a single pass through the list.

Now let the two values and their probabilities vary from book to book.
Only Alice knows the realized values. The seller knows their
distributions and can offer lotteries over collections of books.
How long does it take to earn at least 99\% of the optimal
expected revenue?

Let \(0<\varepsilon<1\) be the fraction of optimal revenue the
seller can afford to lose. Our earlier work~\cite[Theorem~2]{lsx26}
gives an efficient polynomial-time approximation scheme (EPTAS).
For fixed \(\varepsilon\) the running time is polynomial in the input
length, with degree independent of \(\varepsilon\). Can the running
time also be polynomial in \(1/\varepsilon\)? This would give a
fully polynomial-time approximation scheme (FPTAS).
Daskalakis, Deckelbaum, and Tzamos~\cite[Section~7]{ddt14} wrote,
\textquotedblleft Indeed, this remains an open question even in the
case of a single additive bidder.\textquotedblright

Our answer is that the problem has an EPTAS but no FPTAS unless
\(\mathrm{NP}\subseteq\mathrm{BPP}\), even for two values per item.

Given the buyer's report, the seller draws a set of items and a
payment. The buyer's utility is the expected value of the items
she receives less her expected payment. For every realization of
her values, the incentive constraint requires that telling the truth
maximize her utility. The participation constraint requires this
utility to be nonnegative, since she can always walk away.

\subsection{Our Result}\label{sec:result}

\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[Main Theorem, informal]
Unless \(\mathrm{NP}\subseteq\mathrm{BPP}\), there is no fully
polynomial-time approximation scheme for maximizing expected revenue
from one additive buyer with independent item values. This holds even
if each item has only two possible values and the seller need only
sample the outcome for each report.
\end{maintheorem}
\end{minipage}}\par
\endgroup\vspace{4pt}

\smallskip
\noindent See \hyperref[thm:main]{Theorem~\ref*{thm:main} in
Section~\ref*{sec:theorem}} for the formal statement.

The seller is given the two values of each item, their probabilities,
and the allowed loss \(\varepsilon\), all as rationals in binary.
Write \(R\) for the optimal expected revenue. The seller must earn
at least \((1-\varepsilon)R\). The incentive and participation
constraints must hold exactly in expectation, allowing for randomness
in both constructing the mechanism and filling an order. An FPTAS
must take expected time polynomial in the input length and
\(1/\varepsilon\) for construction and for one draw on any report.

\subsection{Why the Result Matters}\label{sec:meaning}

What does the next nine cost? For \(99\%\) of optimal revenue,
our earlier algorithm writes down a menu in polynomial time.
A menu lists options, each specifying a price and a delivery
probability for each book. For \(99.9\%\) the degree of the
polynomial stays the same. Only the factor depending on the
allowed loss changes. With an FPTAS we could bound this factor
by a fixed power of \(1/\varepsilon\). Each extra nine would
increase this bound by at most a constant factor.

Could writing down the menu account for the whole difficulty?
In the original bookstore with \(m\) books, a menu earning at least
\(1-1/m\) times the optimum needs exponentially many
options~\cite[Appendix~B, Lemma~8]{lsx26}. Yet the seller
can earn the optimum and fill any order in linear time by charging
a dollar per book. A lower bound on menu size alone leaves open
the possibility of an FPTAS. Unless \(\mathrm{NP}\subseteq\mathrm{BPP}\),
Theorem~\ref{thm:main} rules one out even if the seller need
only draw the outcome of one sale at a time.

\paragraph{How much does accuracy cost?}
With two values per item we can bound the factor depending on
accuracy by \(2^{O(\varepsilon^{-10})}\)
(Theorem~\ref{thm:binaryupper}). A single exponential in a power
of \(1/\varepsilon\) suffices for any fixed number of values per
item. For unrestricted finite lists we give a double exponential
bound (Theorem~\ref{thm:finiteupper}).
If some problem in \(\mathrm{NP}\) has no bounded-error randomized
algorithm taking expected time \(2^{n^{o(1)}}\) on inputs of length
\(n\), the factor must reach \(2^{(1/\varepsilon)^\delta}\)
at infinitely many precisions for some \(\delta>0\)
(Corollary~\ref{cor:time}).

\paragraph{What if the buyer can gain a little by lying?}
Even when the sum of the highest values is at most one, allowing
an inverse-polynomial gain from misreporting or walking away
leaves the hardness result intact. The bound need only hold on
average over the buyer's types (Corollary~\ref{cor:regret}).

\subsection{Hiding Several Values at Once}\label{sec:hiding}

Suppose Alice gets each of two books with probability one half
when she reports both as worthless. If one book is worth a dollar
to her, the offer is worth fifty cents before payment. If both are,
it is worth a dollar. To keep her from hiding both values, the seller
must let her utility from telling the truth rise by at least a
dollar as the two values go from zero to one.

Let \(S\) be the set of items the buyer reports high. Write \(u(S)\)
for her utility when \(S\) is her true set and she reports it.
On report \(S\) she receives item \(i\) with probability \(x_i(S)\).
Let \(d_i\) be the difference between the two values of item \(i\).
A buyer whose true set is \(S\cup A\), with \(A\) disjoint from \(S\),
can hide all of \(A\) by reporting \(S\). She then pays what a
buyer with true set \(S\) pays in expectation. Hence
{\boldmath
\[
 u(S\cup A)-u(S) \ \ge\ \sum_{i\in A}d_i x_i(S).
\]}

Fix the buyer's utility at every report. Delivering a book more
often when its reported value is positive lets the seller charge
more. If the book is reported low, every set \(A\) containing it
limits that increase. We use a \technique{weighted sum of incentive
constraints} to bound the revenue from all items at once
(Lemma~\ref{lem:clique}).

\subsection{Why the Result Is Unexpected}\label{sec:unexpected}

When book values are independent draws from one distribution
with a fixed number of values, the seller can find an optimal mechanism in
polynomial time~\cite[Theorem~1 and Remark~1]{dw12}. With two
values, item prices and a discount for buying all the books
suffice~\cite[Theorem~1.1]{cmpy18}. When the distributions differ,
even deciding whether an optimal mechanism delivers a given item
on a given report can be hard~\cite[Theorem~1]{ddt14}.

Why should a decision on one report matter for approximation?
In the opening example each report has probability \(2^{-100}\).
Even charging the full value of all the books on that report
contributes at most \(100/2^{100}\) dollars in expectation.
One might hope to give up that much revenue. But Alice can make
that report whatever her true values are. In our instances the
buyer can hide high values on so many reports that even the best
way of preventing these deviations costs enough revenue for an
FPTAS to detect the loss.

\subsection{Ideas of the Proof}\label{sec:ideaexample}

Given a graph and an integer \(k\), we ask whether the graph has
a \(k\)-clique, a set of \(k\) pairwise adjacent vertices. We
construct independent item values and a revenue threshold.
Without a \(k\)-clique the seller can exceed the threshold.
With a \(k\)-clique every mechanism satisfying the incentive and
participation constraints falls short. In either case the distance
from \(R\) to the threshold is at least an inverse polynomial in
the size of the graph.

\paragraph{Making one clique matter on many reports.}
Give each vertex an item, high with probability one half. If the
clique has \(k\) vertices, how often does a truthful report list all
\(k\) items as low? Only a fraction \(2^{-k}\) of the time.
We give each vertex a group of items instead. On almost every
report, close to half the items in every group are low. We can
now choose one low item from each group of the clique after
seeing the report \(S\). These items form the hidden set \(A\).

We set a target for the buyer's utility. It has a linear term in
the reported values and a quadratic term in the counts of high
items in the groups. We choose the delivery probabilities so that
the change in target utility from \(S\) to \(S\cup A\) equals
\(\sum_{i\in A}d_i x_i(S)\) plus a quadratic form in the counts
of hidden items. Without a \(k\)-clique the form is nonnegative
for every \(A\). For the set chosen from a clique it is negative.
The buyer would gain by hiding \(A\).

\paragraph{Can the seller deliver other items more often?}
The seller can restore the inequality by delivering the items in
\(A\) less often. Could the seller make up the lost revenue on other
items? Figure~\ref{fig:five-cycle} shows how to give weight to
the clique inequality without changing the total weight on any
item. Begin with five items on a cycle. Give the inequality for
hiding each neighboring pair weight one half. The sum counts
each item once.

\begin{figure}[htbp]
\centering
\input{figures/five-cycle}
\caption{A triangle illustrates a clique of size three. Each dark
vertex belongs to a separate five-cycle. Changing the pair weights
from (b) to (c) leaves total weight one at each open vertex.
Giving the single clique inequality weight \(1/2\) restores the
missing half at every dark vertex at once.}
\label{fig:five-cycle}
\end{figure}

We attach a five-cycle to each vertex and give each new vertex
a group of items. We choose the quadratic form to vanish for a
pair from neighboring groups on a cycle. This makes the pair
inequalities tight at the target. At each vertex of the clique
we reserve weight for the violated clique inequality. The weighted
sum now counts each delivery with its coefficient in revenue.
It gives a strict loss for \emph{every} choice of deliveries
consistent with the target utilities (Section~\ref{sec:clique}).

\paragraph{Can the seller change prices?}
Giving the buyer more utility at \(S\cup A\) can also keep her
from hiding \(A\). The seller gives up revenue there. Giving her
less utility at \(S\) looks more attractive, since the seller
could charge more at \(S\).

\Needspace{8\baselineskip}
We add two items. Holding the original reports fixed, consider
three reports by Alice. She lists neither new item as high, just
the first, or both.
Each of the last two types can make the preceding report.
Adding the two incentive constraints gives a tight lower bound
on utility at the target when both items are high. To lower this
utility the seller must deliver the first item less often on the
first report or the second less often on the second. We make
either cut cost more than the seller can recover
(Sections~\ref{sec:markers} and~\ref{sec:comparison}).

\paragraph{How can a delivery probability depend on the graph?}
The probability of delivering the second new item must reflect the
quadratic term in our target utility. We use the incentive constraints
to implement a \technique{Boolean circuit}. To read the report for
item \(i\), we give the buyer a set of other high values she can
hide together with \(i\). This deviation is available exactly when
she reports \(i\) low. By choosing the value differences of the
other items we can combine these tests into logic gates. The output
limits how often the seller can deliver the second new item.
The seller could try to change an input by delivering \(i\) less
often. We choose the probabilities of high values so that this costs
more than the change in the output can earn.
Theorem~\ref{thm:program} gives this construction for circuits
of logarithmic depth with bounded fan-in and fan-out computing
a number in \([0,1]\) with logarithmically many binary digits.

\paragraph{What if we see only a sale?}\label{sec:deliveries}
Rare payments could account for most of the revenue. We estimate
\(R\) from deliveries. Raise both values of each of the hundred
books by a cent and charge an extra cent per book delivered.
Every report gives Alice the same utility as before. The seller
earns fifty cents more on average. This bounds the increase in
optimal revenue from below. Removing the surcharge from an
optimal rule at the new values bounds it from above.

Start all low values at zero, where separate sales earn the entire
expected value. Raise them in equal steps to their given levels,
keeping the differences \(d_i\) fixed. Each intermediate rule
gives an upper bound for one step and a lower bound for the next.
Its expected surcharge cancels when we subtract the sums of bounds.
Lemma~\ref{lem:readout} controls the error for near-optimal rules.
On our instances polynomially many draws suffice to tell which
side of the threshold \(R\) is on and hence decide the clique problem.

\subsection{Limits of Existing Arguments and Related Literature}\label{sec:related}

\paragraph{Exact optimization.}
Even pricing the whole collection as one bundle is
\(\#\mathrm{P}\)-hard, yet the instances used to prove this
admit an FPTAS~\cite[Theorem~1 and p.~2]{ddt12}.
Daskalakis, Deckelbaum, and Tzamos~\cite[Theorem~1]{ddt14}
fix an item and a report on which all optimal mechanisms agree
on delivery. Distinguishing probability zero from probability
one is \(\#\mathrm{P}\)-hard even for two values per item.
Chen et al.~\cite[Theorem~1.2 and Corollary~1.4]{cmpy18} show
that computing optimal revenue among deterministic mechanisms is also
\(\#\mathrm{P}\)-hard with two values per item. For approximation
we need a revenue gap that persists when the seller can change
every offer and use lotteries.

Liu, Liu, and Wang~\cite[Theorem~B]{llw26} prove hardness of
computing optimal revenue for one buyer with identically distributed
values when the support size is part of the input. Their subsequent
paper~\cite[Theorem~2.1]{llwthree26} gives \(\#\mathrm{P}\)-hardness
with only three values when the number of buyers can grow.
There the running time is measured in the bit length of the
additive error tolerance. Here we allow time polynomial in the
reciprocal of the relative loss, with one buyer and two values per
item. The distributions may differ.

\paragraph{Choosing bundles.}
Suppose the seller partitions the items into bundles and prices
each bundle separately. Rubinstein~\cite[p.~2 and Theorems~1--2]{rub16}
gives a polynomial-time approximation scheme for the best such
partition and rules out a deterministic FPTAS unless
\(\mathrm{P}=\mathrm{NP}\). Allowing lotteries could raise revenue
on either side of that reduction. Our upper bound in the
low-revenue case must cover every menu of lotteries.

Yan and Gan~\cite[Section~3]{yg26} encode a graph in independent
random variables to study the expected maximum of a subset chosen
in advance. They impose a bound on the size of the chosen subset.
Here the buyer may hide any subset of high values, and
the seller must satisfy the inequalities for all subsets at once.

\paragraph{How the input is given.}
For one buyer with values in \([0,1]\), the randomized scheme of
Cai, Daskalakis, and Weinberg~\cite[Theorem~6]{cdw12} allows
additive errors in revenue and incentives. Its running time is
polynomial in the length of the full type list and the reciprocal
error. Listing two values for each of \(m\) items describes
\(2^m\) types.

\paragraph{Time and menu size.}
Babaioff, Gonczarowski, and Nisan~\cite[Theorem~1.5]{bgn22}
show that a relative loss of \(1/m\) can require exponentially
many menu options in the worst case over \(m\) items.
For a fixed loss and a constant number of values per item,
Kothari et al.~\cite[Theorem~4.6]{kms19} state a quasipolynomial
time bound even when the lists differ.
Our earlier scheme~\cite[Theorem~2 and Appendix~A.4]{lsx26}
writes down a menu with a linear number of options at fixed
accuracy. Its time bound contains a tower of exponentials whose
height grows with \(1/\varepsilon\). We reduce the height to two
for arbitrary finite lists by allowing a longer menu and grouping
items according to their contributions to expected value
(Section~\ref{sec:upper}).

\input{model}
\input{reduction}
\input{clique}
\input{markers}
\input{comparison}
\input{consequences}
\input{upper}

\Needspace{22\baselineskip}
\section*{AI Use Statement}
\phantomsection
\addcontentsline{toc}{section}{AI Use Statement}

\begingroup\small
We used OpenAI's Codex and Anthropic's Claude. In our view, the
decisive human contribution to the discovery of
Theorem~\ref{thm:main} was to change the direction of the search
when Codex had stalled.

Several rounds of autonomous work by Codex produced 37 research
notes. The same obstacle kept arising. An instance on which one
algorithm lost revenue often admitted a simple optimal mechanism.
Even an exponential menu could sometimes be implemented in linear
time. Appendix~\ref{app:failed} describes eight approaches that
fell short.

We asked Codex to revisit recent work on optimal auctions and
suggested that a proof idea from another problem on Hexagon might
carry over. The search led to Liu, Liu, and Wang's work on exact
optimization~\cite{llw26,llwthree26} and to a key idea from
stochastic selection. Yan and Gan~\cite[Section~3]{yg26} encode
a graph in independent random variables while preserving a gap
in expected payoffs large enough to detect by approximation.

This changed the question. Could we choose item distributions
so that a clique forces a detectable revenue loss under
\emph{every} feasible mechanism? Codex wrote six more exploratory
notes and developed the reduction, including the five-cycle
argument and the circuit construction. We believe that without
our intervention the search would have taken substantially more
time and computation and might have missed this approach altogether.

We also asked Codex to isolate the circuit argument, quantify the
cost of accuracy and allow small gains from deviations.
Codex drafted the manuscript and wrote code to test small instances
and check algebraic identities. Claude helped design
Figures~\ref{fig:five-cycle} and~\ref{fig:utility-bounds}, which
Codex drew in TikZ. A separate AI review identified an error in
Section~\ref{sec:markers}. We corrected it by averaging the error
allowances along with the utilities. We rewrote the proofs to make
the main arguments easier to follow, cutting repeated calculations
and inessential details.
\par\endgroup

\clearpage
\begingroup
\small
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\clearpage
\appendix
\counterwithin{theorem}{section}
\input{layer}
\input{auxiliary}
\input{program}
\input{extension}
\input{binary-upper}
\input{finite}
\input{aggregated}
\input{failed}
\end{document}

%% file: figures/five-cycle.tex
\begin{tikzpicture}[font=\footnotesize,inner sep=0pt]
  \definecolor{otblue}{gray}{.10}
  \definecolor{otorange}{gray}{.42}
  \definecolor{otteal}{gray}{.68}
  \definecolor{otpurple}{gray}{.42}
  \definecolor{otgray}{gray}{.68}
  \def\leftCenter{2.57}
  \def\middleCenter{7.57}
  \def\rightCenter{12.38}
  \def\panelTop{2.14}
  \def\petalRadius{.61}
  \def\triangleRadius{.95}
  \def\cycleRadius{1.39}
  \def\transferWidth{1.42}
  \pgfmathsetmacro{\weightRadius}{cos(36)*\cycleRadius+.31}
  \tikzset{
    panel/.style={font=\small,text=otblue,anchor=base},
    vertex/.style={circle,draw=otblue,fill=otblue!0,
      line width=.76pt,minimum size=5.9pt,outer sep=0pt},
    root/.style={vertex,fill=otblue,minimum size=7.6pt},
    weight/.style={text=otblue,font=\small,inner sep=.4pt},
    half/.style={draw=otblue,line width=1.03pt},
    quarter/.style={draw=otorange,line width=.64pt},
    threequarters/.style={draw=otblue,line width=1.65pt}
  }
  \node[panel] (cliqueTitle) at (\leftCenter,\panelTop)
    {\textbf{(a)}\enspace A cycle at each vertex};
  \node[panel] (pairTitle) at (\middleCenter,\panelTop)
    {\textbf{(b)}\enspace Equal pair weights};
  \node[panel] (reserveTitle) at (12.96,\panelTop)
    {\textbf{(c)}\enspace Weight for the clique};

  \begin{scope}[shift={(\leftCenter,-.37)}]
    \foreach \angle/\id in {90/top,210/left,330/right} {
      \coordinate (root-\id) at (\angle:\triangleRadius);
      \coordinate (center-\id) at (\angle:{\triangleRadius+\petalRadius});
      \foreach \j in {1,...,4}
        \coordinate (outer-\id-\j) at
          ($(center-\id)+({\angle+180+72*\j}:\petalRadius)$);
      \draw[draw=otorange,line width=.8pt]
        (root-\id) -- (outer-\id-1) -- (outer-\id-2) --
        (outer-\id-3) -- (outer-\id-4) -- cycle;
      \foreach \j in {1,...,4}
        \node[vertex,minimum size=4.6pt] (added-\id-\j) at (outer-\id-\j) {};
    }
    \draw[draw=otblue,fill=otgray!35,line width=1.12pt]
      (root-top) -- (root-left) -- (root-right) -- cycle;
    \foreach \id in {top,left,right}
      \node[root] (clique-\id) at (root-\id) {};
    \node[text=otblue] (cliqueLabel) at (0,-.12) {clique};
  \end{scope}

  \foreach \panel/\cx/\mode in {equal/\middleCenter/0,reserved/\rightCenter/1} {
    \begin{scope}[shift={(\cx,0)}]
      \foreach \j in {0,...,4}
        \coordinate (\panel-point-\j) at ({72*\j}:\cycleRadius);
      \foreach \j/\next/\kind/\numerator in
          {0/1/quarter/1,1/2/threequarters/3,2/3/quarter/1,
           3/4/threequarters/3,4/0/quarter/1} {
        \ifnum\mode=0
          \draw[half] (\panel-point-\j) -- (\panel-point-\next);
          \node[weight] (\panel-weight-\j) at ({36+72*\j}:\weightRadius)
            {\(\tfrac{1}{2}\)};
        \else
          \draw[\kind] (\panel-point-\j) -- (\panel-point-\next);
          \node[weight] (\panel-weight-\j) at ({36+72*\j}:\weightRadius)
            {\(\tfrac{\numerator}{4}\)};
        \fi
      }
      \foreach \j in {1,...,4}
        \node[vertex] (\panel-item-\j) at (\panel-point-\j) {};
      \node[root] (\panel-root) at (\panel-point-0) {};
    \end{scope}
  }
  \draw[draw=otblue,line width=.75pt,dash pattern=on 2.5pt off 1.7pt,
        -{Stealth[length=5pt,width=4pt]}]
    (reserved-root.east) -- ++(\transferWidth,0)
    node[midway,weight,above=3pt] (releasedWeight) {\(\tfrac12\)}
    node[midway,text=otblue,below=3.5pt] (cliqueDestination) {clique};
\end{tikzpicture}

%% file: model.tex
\section{Model}\label{sec:model}

A seller has one copy of each of \(m\) items. The buyer privately
observes all the item values. The seller knows their independent
distributions and commits to a mechanism before learning the buyer's
report. On receiving the report the seller draws a set of items and
a payment. The buyer can instead walk away.

For item \(i\), write \(a_i\ge0\) for the low value and \(d_i>0\)
for the difference between the two values. The high value \(a_i+d_i\)
occurs with probability \(0<p_i<1\). The input lists these numbers
as rationals in binary. A type is the set \(S\subseteq[m]=\{1,\ldots,m\}\)
of high items. The buyer is risk neutral and values a set at the
sum of its item values. With a hundred books at \(a_i=0\), \(d_i=1\),
and \(p_i=1/2\), a buyer of type \(S\) values the whole collection
at \(|S|\) dollars.

\paragraph{Truthful mechanisms.}
Write \(x_i(S)\) for the probability of delivering item \(i\) on
report \(S\), and \(u(S)\) for the utility of type \(S\) on this
report. The expected payment is
\[
   \sum_i a_i x_i(S)+\sum_{i\in S}d_i x_i(S)-u(S).
\]
Payments must have finite expectation but may have unbounded support.
A mechanism is feasible if \(u(S)\ge0\) for every \(S\) and no
type gains from a false report. For any two sets \(S,B\),
truthfulness requires
\begin{equation}\label{eq:ic}
 u(B)\ \ge\ u(S)+\sum_{i\in B\setminus S}d_i x_i(S)
                  -\sum_{i\in S\setminus B}d_i x_i(S).
\end{equation}
The right side is the utility of type \(B\) from report \(S\).
These inequalities cover arbitrary correlations among deliveries
and payments. Conversely, the seller can implement any feasible table
by drawing the items independently and charging the indicated
expected payment.

Let \(R\) denote the maximum expected payment under truthful reporting.
For existence we use \technique{compactness}. Subtracting the minimum utility from all utilities
preserves \eqref{eq:ic} and weakly raises revenue. With minimum zero,
\eqref{eq:ic} bounds all utilities by \(\sum_i d_i\). Revenue thus attains its maximum on a nonempty compact set. Participation bounds \(R\)
by the expected value of all the items.

\paragraph{Running time.}
Given the lists and a rational \(0<\varepsilon<1\), an FPTAS constructs
a program that draws an outcome on each report. We require a common
polynomial bound in the total input length and \(1/\varepsilon\) on
the expected construction time and on the expected time for one draw
at any report. We use the bit model with independent fair bits.
The expectations defining the table include the randomness of both
stages. Equivalently, the program may draw fresh construction coins
after each report. We require feasibility exactly and expected revenue
at least \((1-\varepsilon)R\).

This formulation also covers an indirect mechanism with an efficient
simulator of the equilibrium outcome for each type, as in
Daskalakis, Deckelbaum, and Tzamos~\cite[Sections~1.1 and~2]{ddt14}.
The \technique{revelation principle} applies because a buyer could
play the equilibrium strategy of any other type. The simulator
gives a feasible direct mechanism with the same revenue.

\paragraph{Notation.}
We write \(b_+=\max\{b,0\}\) and \(b_-=(-b)_+\).
The following quantities recur throughout the proof.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Meaning\\
\midrule
\(a_i,\ a_i+d_i,\ p_i\) & Low value, high value, probability of the high value\\
\(S,\ S+i\) & Reported high items and \(S\cup\{i\}\)\\
\(D_S=\sum_{i\in S}d_i\) & Increase in total value over the all-low type\\
\(x_i(S),\ u(S)\) & Delivery probability and truthful utility\\
\(R,\ \varepsilon\) & Optimal expected revenue and allowed relative loss\\
\bottomrule
\end{tabular}
\end{center}

\section{The Cost of Accuracy}\label{sec:theorem}

Even a program that reveals only the outcome of one sale at a time
would suffice to solve an NP-complete problem.

\begin{theorem}[Main Theorem]\label{thm:main}
Suppose that for every list of independent two-point item values
and every rational \(0<\varepsilon<1\), an algorithm constructs
and implements a feasible mechanism for one additive buyer with
expected revenue at least \((1-\varepsilon)R\). If construction
and sampling at each report take expected time polynomial in the
input length and \(1/\varepsilon\), then
\(\mathrm{NP}\subseteq\mathrm{BPP}\).
\end{theorem}

The conclusion applies to arbitrary finite lists of item values
since they include the two-point inputs. It leaves room for a
polynomial-time algorithm at every fixed loss. For instance, at
a loss of one percent our earlier algorithm~\cite[Theorem~2]{lsx26}
already writes down a menu. Here a single polynomial must bound
the running time at every requested precision.

%% file: reduction.tex
\subsection{From a Clique to a Revenue Loss}\label{sec:overview}

The five-cycle in Section~\ref{sec:ideaexample} bounds revenue
when every utility is fixed at its target. How close do utilities
have to be for the argument to work? It would be costly to control
each report separately. Some have exponentially small probability.
We will only need the \emph{mean absolute difference} from the
target under the buyer's distribution.

\paragraph{Which reports enter the average?}
The weighted constraints compare utilities at \(S\) and \(S\cup A\).
If many choices led to the same rare set \(S\cup A\), the seller
might profit by changing just that utility. Once we fix a
\(k\)-clique, we choose uniformly among the low items in each
of its groups. On the reports we use, each group has close to
as many high items as low items.
The number of ways to reach a set is then close to the number
of choices at the starting set. Section~\ref{sec:clique} shows that
even across all \(k\) groups the probability of reaching a given
set from these reports is at most twice its original probability.

\paragraph{What makes a change in utility costly?}
In Section~\ref{sec:bounds} we first study a seller facing an
upper bound on the buyer's utility. Different sets of hidden items
can have the same total value difference. At the same upper bound,
these sets give different restrictions on deliveries. We choose
the differences to obtain the restrictions needed for the two
additional items in Section~\ref{sec:markers}. Their combined
effect is to make a change in utility cost more on average than
the seller gains from changing deliveries.

The original auction imposes no such upper bound. Appendix~\ref{sec:layer}
derives the comparison we need by adding two groups of identical
items and one item that is rarely high. Appendices~\ref{sec:auxiliary}
and~\ref{sec:program} construct the sets of hidden items.
Appendix~\ref{sec:extension} accounts for sales when the items used
to impose the restrictions are themselves high.
Section~\ref{sec:comparison} combines the revenue bounds and
proves Theorem~\ref{thm:main}. We first establish how accurately
we can estimate \(R\) from deliveries.

\subsection{Estimating Revenue from Deliveries}\label{sec:readout}

A revenue guarantee for a program with rare payments need not give
a useful bound on the variance of its payments. Each item, on the
other hand, is either delivered or withheld. We vary the low values
to learn what the deliveries tell us about revenue.

\begin{lemma}\label{lem:readout}
Suppose the algorithm in Theorem~\ref{thm:main} exists. For every
rational \(\tau>0\) we can estimate \(R\) to additive error \(2\tau\)
with probability at least \(11/12\), in expected time polynomial
in the input length, \(1/\tau\) and \(\sum_i(a_i+d_i)\).
In each call we observe only the items delivered.
\end{lemma}

\begin{proof}
For \(0\le z\le1\), replace the values of item \(i\) by
\(za_i\) and \(za_i+d_i\), keeping \(p_i\) fixed. Write \(R(z)\)
for the new optimum. We know \(R(0)=\sum_i p_i d_i\) since separate
sales at the high values extract all surplus.

We use a \technique{price adjustment}. Any feasible mechanism at
\(z\) works at \(z'\) if the seller
adds \((z'-z)a_i\) to the bill for each delivered item \(i\).
Every type gets the same utility as before from every report.
The change in revenue is
\((z'-z)\E\sum_i a_i x_i(S)\). This comparison also holds for
negative changes, since we allow transfers in either direction.

Take \(l=\lceil1+2\sum_i a_i/\tau\rceil\) equal steps from zero
to one. At \(j/l\), let \(b_j\) denote the expected sum of \(a_i\)
over items delivered by the algorithm to a truthful buyer. Use
\[
 \varepsilon=\min\left\{\frac12,\
   \frac{\tau}{2l(1+\sum_i(a_i+d_i))}\right\}.
\]
Participation bounds the additive loss at each point by \(\tau/(2l)\).
Moving the mechanism at each endpoint of a step to the other
endpoint gives
\[
 \frac{b_j-\tau/2}{l}\le
 R\bigl((j+1)/l\bigr)-R(j/l)
 \le\frac{b_{j+1}+\tau/2}{l}.
\]
By \technique{telescoping}, the two sums of expected surcharges differ by \((b_l-b_0)/l\).
Since \(0\le b_j\le\sum_i a_i\),
\begin{equation}\label{eq:interpolate}
 \left| R-R(0)-\frac1l\sum_{j=0}^{l-1}b_j\right|\le \tau .
\end{equation}

In each trial draw \(j\) uniformly from
\(0,\ldots,l-1\), draw the type, construct the mechanism afresh
and sum \(a_i\) over the delivered items. This bounded observation
has mean \(l^{-1}\sum_{j<l}b_j\). \technique{Hoeffding's inequality} gives
error at most \(\tau\) with failure probability at most \(1/12\)
using \(O(1+(\sum_i a_i/\tau)^2)\) independent trials. The modified
inputs have polynomial bit length. \technique{Rejection sampling} gives the
required rational draws in expected polynomial time. Adding \(R(0)\)
gives error at most \(2\tau\).
\end{proof}

\section{Which Allocations Can the Seller Choose?}\label{sec:bounds}

We now construct the instances on which to estimate \(R\).
It is convenient to work with the buyer's utility and with the
delivery probabilities of the items she reports low.

\paragraph{Normalizing high items.}
For a given report, raise the probability of delivering each
reported high item to one, charging its high value for the extra
probability. This leaves truthful utility unchanged. Since the
high value is the largest possible value, no other type gains from
the change. The adjustment weakly raises revenue. We make it only
in the optimization defining \(R\).

For \(i\notin S\), put \(y_i(S)=d_i x_i(S)\). This is what type
\(S+i\) gains in value from the offer at \(S\) relative to type \(S\).
With all reported high items delivered, \eqref{eq:ic} is equivalent to
{\boldmath
\begin{equation}\label{eq:binary}
\begin{aligned}
 0\le u(S+i)-u(S)&\le d_i &&(i\notin S),\\
 \sum_{i\in A}y_i(S)&\le u(S\cup A)-u(S) &&(A\cap S=\varnothing),
\end{aligned}
\end{equation}}
where \(0\le y_i(S)\le d_i\).
Necessity follows by changing one report in either direction and
then considering the buyer who hides \(A\). For sufficiency, apply
the second inequality to \(A=B\setminus S\), then use the first to
remove the items in \(S\setminus B\) from \(S\cup B\). This gives
\eqref{eq:ic}, including deviations that raise some reports and
lower others. Expected revenue is
\begin{equation}\label{eq:revenue}
 \sum_i p_i(a_i+d_i)
 +\E_S\left[\sum_{i\notin S}\frac{a_i}{d_i}y_i(S)-u(S)\right].
\end{equation}

\paragraph{A problem with bounds on utility.}
We will need to choose the coefficient of utility and to limit
how much utility the buyer can get at a specified total \(D_S\).
We can do both by adding items to the auction.

For the moment keep only the positive integer differences \(d_i\)
and probabilities \(p_i\). Write \(w_i=p_i d_i\) for the expected
increase in the value of item \(i\) above its low value. For a
positive integer \(T=2H\) impose
\begin{equation}\label{eq:band}
  L(S)=(D_S-H)_+\ \le\ u(S)\ \le\
  C(S)=H+(D_S-T)_+ .
\end{equation}
For a rational coefficient \(\lambda\) let \(\Phi\) be the maximum of
\begin{equation}\label{eq:objective}
 \mathcal V(u,y)=\E_S\left[\lambda u(S)
             +\sum_{i\notin S}w_i y_i(S)\right]
\end{equation}
subject to \eqref{eq:binary} and \eqref{eq:band}. This is a
nonempty compact problem since \(u=L,\ y=0\) is feasible.
For \(0<\eta<1\), let \(\Phi_\eta\) be the maximum under
\eqref{eq:binary}, \(u\ge0\), and
\begin{equation}\label{eq:budget}
 u(S)\le C(S)+q_S,\qquad q_S\ge0,\qquad \E_S q_S\le\eta .
\end{equation}
Here we drop the lower bound \(L\). All types have positive
probability, so this maximum also exists. The separate variables
\(q_S\) will let us average over identical copies of an item.

Lemma~\ref{lem:layer} in Appendix~\ref{sec:layer} gives an auction
and computable constants \(a>0,b\) such that
{\boldmath
\begin{equation}\label{eq:reduce}
              \Phi\le (R-b)/a\le\Phi_\eta .
\end{equation}}
The construction time, \(1/a\) and the sum of the high values are
polynomial in the input length, \(T,\sum_i d_i,|\lambda|\) and
\(1/\eta\). In particular, it suffices to construct a gap between
a lower bound on \(\Phi\) without a clique and an upper bound on
\(\Phi_\eta\) with a clique. The latter must allow the seller to
concentrate the entire error budget on rare reports.

%% file: clique.tex
\section{A Revenue Loss from Hiding a Clique}\label{sec:clique}

We first hold utility fixed and ask how much the seller can earn
from the allocation term in \eqref{eq:objective}. We also need to
know how much the seller can recover by changing utilities.
The relevant measure of this change is the mean absolute error
under the original distribution of types.

\subsection{Which Deviations Bind?}

Take a graph on \(n\) vertices and \(3\le k\le n\). Attach a
five-cycle to each vertex by adding four vertices used only in that
cycle. Call the original vertex of each cycle its root. Give each
of the \(5n\) vertices a group of \(m_0=2^{16}n^3\) items. These
\(N=5n m_0\) items will be called ordinary. We take
\[
 \Delta=10000N,\qquad d_i=\Delta+100i,\qquad p_i=1/2
 \quad(1\le i\le N).
\]
Write \(W=\sum_{i=1}^N d_i\). The small differences between these
\(d_i\)'s let us identify a particular item later. Here we use
only that they lie in \([\Delta,1.01\Delta]\).

We choose edge weights to make every cycle edge give equality in
a joint incentive constraint. Start with a matrix \(Q\) whose entries
are all \(k-2\). Subtract \(2(k-2)\) at the two entries of each
cycle edge and \(k-1\) at the two entries
of every original edge. In particular, if \(e_v\) denotes a unit
vector, then
\begin{equation}\label{eq:directions}
 (e_v+e_w)^\top Q(e_v+e_w)=0\quad\text{on cycle edges},\qquad
 \ind_C^\top Q\ind_C=-k\quad\text{on a \(k\)-clique \(C\)} .
\end{equation}
In the absence of a \(k\)-clique we have \(z^\top Qz\ge0\) for
all \(z\ge0\). To see this, fix the total mass. If two nonadjacent
vertices carry positive mass, the form is affine in the split of
their mass. We can move all of it to one endpoint without increasing the
form. Repetition leaves a clique.
On a cycle edge the form is \((k-2)(z_v-z_w)^2\). On at most \(k-1\)
roots it is \((k-1)\sum_v z_v^2-(\sum_v z_v)^2\ge0\) by
\technique{Cauchy--Schwarz}. These cases exhaust the cliques since each added
vertex has two nonadjacent neighbors.

For an ordinary report \(S\) let \(s_v\) count the high items in
group \(v\), and write \(v(i)\) for the group of item \(i\).
Take any \(0<c<1\) for now. We use the smallest powers of two
\(2^a\ge8W\) and \(2^b\ge8kN\) to keep the following utility
adjustment easy to compute. Put
\begin{equation}\label{eq:quadratic}
 t=c/2^a,\qquad \gamma=t\Delta/2^b,\qquad
 f(S)=-tD_S+\gamma s^\top Qs .
\end{equation}
Our target utility, up to an additive constant, is \(D_S/2+f(S)\).
For each low item the target \(y_i(S)\) is
\[
 G_i(S)=(1/2-t)d_i+2\gamma (Qs)_{v(i)}.
\]
Indeed, if \(z\) counts the items of \(A\) by group and \(A\cap S\)
is empty, then
\begin{equation}\label{eq:increment}
 D_A/2+f(S\cup A)-f(S)=\sum_{i\in A}G_i(S)+\gamma z^\top Qz .
\end{equation}
Since \(|Q_{vw}|\le k\) and \(\sum_v s_v\le N\), the quadratic
correction in either \(G_i\) or the single-item increment is at
most \(td_i/3\) in absolute value. Both lie between
\((1/2-4t/3)d_i\) and \((1/2-2t/3)d_i\). In particular,
\(0\le-f(S)\le4tW/3<c/2\). Without a \(k\)-clique the targets
satisfy all of \eqref{eq:binary} by \eqref{eq:increment}.

\subsection{Why Reallocating Items Does Not Recover the Loss}

A fixed choice of one item from each of \(k\) groups would leave
us with probability \(2^{-k}\) that all are low. Instead we choose
the items after seeing the report. We will bound the probabilities
of the reports reached by changing those items to high.

\begin{lemma}\label{lem:clique}
Suppose the graph contains a \(k\)-clique. For every table satisfying
\eqref{eq:binary} on the ordinary items and every constant \(b_0\),
{\boldmath
\begin{equation}\label{eq:loss}
 \E_S\sum_{i\notin S}w_i\bigl(y_i(S)-G_i(S)\bigr)
 \ \le\ -g+2W\,\E_S|u(S)-b_0-D_S/2-f(S)|,\qquad
 g=\frac{t\Delta^2}{10^5 n}.
\end{equation}}
\end{lemma}

\begin{proof}
Write \(e(S)=u(S)-b_0-D_S/2-f(S)\).
We use a \technique{weighted sum of incentive constraints} to match
the coefficients \(d_i=2w_i\) in \eqref{eq:binary}. Each cycle edge contributes zero quadratic
remainder and the clique contributes a strictly negative one.

\proofstep{Choosing a deviation on a typical report}
Call \(S\) typical if every group has \(m_0-s_v\) low items
with \(|s_v-m_0/2|\le m_0/(64n)\). \technique{Hoeffding's inequality}
and the \technique{union bound} give exceptional probability at most \(p_*=10n\exp(-32n)\).
On a typical report the sum of the low \(d_i\)'s in each group
is within \(m_0\Delta/32\) of \(m_0\Delta/2\).

Fix a \(k\)-clique \(C\). Independently in each of its groups,
choose a low item uniformly. Give the inequality for the resulting
set weight \(\tau=m_0\Delta/16\), averaging over these choices.
The weight still needed on a low item \(i\) in group \(v\) is
\[
 h_i=d_i-\ind_{\{v\in C\}}\tau/(m_0-s_v),\qquad
 0.85\Delta\le h_i\le1.02\Delta .
\]
Let \(b_v\) be the sum of these remaining weights in group \(v\).
Number the vertices of each cycle modulo five. Give edge
\((j,j+1)\) weight
\[
 \lambda_j=(b_j-b_{j-1}+b_{j-2}-b_{j-3}+b_{j-4})/2 .
\]
Then \(\lambda_{j-1}+\lambda_j=b_j\). Since only the root of
a cycle can belong to \(C\),
\[
 |\lambda_j-m_0\Delta/4|\le(5m_0\Delta/32+\tau)/2,
 \qquad 0<\lambda_j\le3m_0\Delta/8 .
\]
At each endpoint \(v\) choose one low item with probability
\(h_i/b_v\), independently across the two endpoints. The two
incident edges together supply precisely the missing \(h_i\).

\proofstep{Averaging over the reports reached}
For a cycle edge or the clique, let \(A\) be the set just drawn.
The inequality for \(A\) bounds the sum of \(y_i(S)-G_i(S)\)
over \(A\) by \(e(S\cup A)-e(S)\) plus the remainder in
\eqref{eq:increment}. Thus on each typical report the weighted
sum bounds \(\sum_{i\notin S}d_i(y_i(S)-G_i(S))\) by the weighted
utility errors less \(k\gamma\tau\).

For the \technique{change of measure}, keep the original probabilities
of the typical sources. If we choose uniformly in each group of a
fixed set \(J\), a destination \(B\) has \(s_v(B)\) possible
predecessor choices in each changed group \(v\). All reports have
the same probability. The mass reaching \(B\), divided by its
prior probability, is at most
\[
 \prod_{v\in J}\frac{s_v(B)}{m_0-s_v(B)+1}
 \le\left(\frac{1+1/(32n)+2/m_0}{1-1/(32n)}\right)^{|J|}
 <1.1
\]
whenever a typical predecessor exists, since \(|J|\le n\).
For a cycle edge the two choices increase the bound by at most
\((1.02/0.85)^2\), so the ratio stays below two. The sum of the
individual upper bounds on the weights is at most
\(5n(3m_0\Delta/8)+\tau\le 2N\Delta/5\).
The total error from the two ends is therefore at most
\(6N\Delta\,\E|e(S)|/5\).

\proofstep{Exceptional reports}
Apply the single-item constraints on these reports. The remainder
per item is \(\gamma(k-2)\). For the errors we may include all reports
because flipping a fair bit gives
\(\E[\ind_{\{i\notin S\}}(|e(S+i)|+|e(S)|)]=\E|e(S)|\).
The exceptional contribution is at most
\(W(\gamma(k-2) p_*+\E|e(S)|)\).
Now \(p_*<1/8\), \(W\gamma(k-2) p_*\le k\gamma\tau/8\) and
\(k\gamma\tau\ge t\Delta^2/(1280n)\).
Combining the bounds and dividing by two gives \eqref{eq:loss}.
\end{proof}

%% file: markers.tex
\section{Making the Target Utilities Worthwhile}\label{sec:markers}

Lemma~\ref{lem:clique} bounds the seller's gain from changing deliveries
in terms of the change in utility. We now give the seller a reason
to keep utility close to the target. The buyer's value for each
of two more items can change from low to high. Her gain from
concealing the first high value will account for the linear part
of the target. Her gain from concealing the second will supply the
quadratic adjustment.

\subsection{Two More Items}

Call the two items \(X,Y\) the markers. The ordinary items and the
markers form the small items. We will add large items later.
Call a report \(r\) \emph{pure} if all large items are low. Write it as
\((00,S),(01,S),(10,S)\) or \((11,S)\), giving the high bits of
\(X,Y\) in that order and the ordinary high set \(S\).

We want to charge a loss of \(\kappa=100W\) per unit of excess utility.
Take \(d_Y=10^5 W\) and \(p_Y=1/2\). In Section~\ref{sec:clique}
choose \(c=2^{-h}\) as in Theorem~\ref{thm:program}. The choice only
depends on the ordinary items, the graph and \(d_Y\). The reason
is that the function to be evaluated, \(1/2-f(S)/c\), is independent
of \(c\). After this choice, both \(1/c\) and \(1/g\) are polynomially
bounded. Take
\[
 \rho=\min\{1/10,\,g/(10^4(d_Y+W)^2)\},\qquad p_X=1-\rho ,
\]
and let \(d_X\) be the least multiple of \(100\) at least
\(100(d_Y+\kappa/\rho)\). Thus the states with \(X\) low are
rare, yet the cost of reducing its delivery probability in those
states is large. Write \(W_{\rm s}=W+d_X+d_Y\).

The target utility increases from concealing the two markers are
\[
 A_S=d_X/2-W+D_S/2,\qquad B_S=d_Y/2-c/2+f(S).
\]
In particular, \(A_S+B_S\) differs from the target in
Lemma~\ref{lem:clique} by a constant. The following table specifies
utility and all low small allocations in units of value. Every high item
is delivered for sure.
\begin{equation}\label{eq:target}
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}cc}
\toprule
 r & \bar u(r) & \bar y_i(r)\ (i\notin S,\ i\le N)
    &\bar y_X(r)&\bar y_Y(r)\\
\midrule
 (00,S)&0&0&A_S&0\\
 (01,S)&0&0&d_X/2&\text{high}\\
 (10,S)&A_S&d_i/2-2td_i&\text{high}&B_S\\
 (11,S)&A_S+B_S&G_i(S)&\text{high}&\text{high}\\
\bottomrule
\end{array}
\end{equation}

Before extending these offers to the large items, we check that
no buyer gains by switching between two pure reports.

\begin{lemma}\label{lem:small}
At every pure report, \(0\le\bar u(r)\le D_r/2\) and
\(0\le\bar y_i(r)\le d_i/2\) for every low small item. If the
graph has no \(k\)-clique, the table satisfies all incentive
constraints between pure reports.
\end{lemma}
\begin{proof}
The bounds on \(f\) and its increments give the first claim and
the single-item utility bounds in \eqref{eq:binary}. For the move
from \(01\) to \(11\) we use \(d_X/2\le A_S+B_S\le d_X\),
since \(d_Y>4W\) and \(d_X>4(d_Y+W)\).

From \(00\) or \(01\) the only low item delivered with positive
probability is \(X\). Adding it raises utility by at least its
entry in the table, and further additions can only raise utility.
From \(10\), adding ordinary items alone gives an increase of
\(d_i/2\) each. If \(Y\) is also added, add it first. Its increase
is \(B_S\) and the subsequent increments are at least
\((1/2-4t/3)d_i\). From \(11\) use \eqref{eq:increment} and the
absence of a clique. This covers every joint deviation in
\eqref{eq:binary}.
\end{proof}

\subsection{Using the Upper Bound on Utility}

We next add items with differences between \(3M\) and \(25M\),
where \(M\) will be a sufficiently large polynomial in \(n\).
Set \(T=120M\) and \(H=60M\) in \eqref{eq:band}. Consider a pure
report \(r\). We compare the increase in utility available up to \(H\)
with the remaining distance to \(T\). Their ratio is
\[
 \theta_r=\frac{H-u(r)}{T-D_r}.
\]
For every low item write \(z_j=y_j(r)-\theta_r d_j\). For a set \(B\)
of low items put \(e=D_r+D_B-T\). Combining the joint bound in
\eqref{eq:binary} with \(u(r\cup B)\le C(r\cup B)\) gives
\begin{equation}\label{eq:offset}
     \sum_{j\in B}z_j\le (1-\theta_r)e_+ +\theta_r(-e)_+ .
\end{equation}
This is equivalent to \(u(r)+\sum_{j\in B}y_j(r)\le C(r\cup B)\).
Figure~\ref{fig:utility-bounds} shows why an exact match
\(D_B=T-D_r\) forces the sum of the deviations \(z_j\) to be at
most zero. We will choose which sets give such matches.

\begin{figure}[htbp]
\centering
\input{figures/utility-bounds}
\caption{The bounds in~\eqref{eq:band} meet at \((T,H)\).
The dashed line passes through the starting report, shown
schematically. At \(T+e\), the vertical distance from this line
to the upper bound \(C\) gives the right side of~\eqref{eq:offset}.
It vanishes at \(e=0\).}
\label{fig:utility-bounds}
\end{figure}

\paragraph{Averaging over copies.}
Every large item type has eight independent copies with identical
parameters. For the upper bound we use \technique{symmetrization}. We average
any table feasible for \(\Phi_\eta\) over permutations within each type. We permute
allocations and their item indices together. We also permute the
variables \(q_S\) in \eqref{eq:budget}. This preserves every
linear constraint after averaging, the objective, and the mean
of the \(q_S\)'s, since the prior is invariant. For the averaged
table we need only \((u(S)-C(S))_+\le q_S\). The mean positive
part can decrease strictly. On every pure report the averaged
allocations of copies coincide.

We henceforth use the averaged table for the upper bound. Set
\[
 \epsilon_r=\max_{\substack{B\cap r=\varnothing\\ |B|\le42}}
                         q_{r\cup B}.
\]
For \(|B|\le42\), \eqref{eq:offset} now holds with \(\epsilon_r\)
added to the right side. We will bound its expectation in
Lemma~\ref{lem:extension}. The bound of \(42\) concerns only the
comparisons used for the upper bound. To construct a feasible
mechanism we check \eqref{eq:offset} for every \(B\) with zero
error.

\paragraph{Choosing the sets.}
We describe the part of the construction from
Appendix~\ref{sec:auxiliary} used below. Some large items, called
gates, have allocations we want to compare. We give type \(j\)
total weight \(v_j\) by taking \(p_i=v_j/(8d_i)\) for each copy
\(i\). We write \(z_j\) for their common deviation.
An instruction specifies a multiset of five gate types and an
integer \(q\). A further item, the filler, makes the sum of the
five differences and its own difference \(T-q\). We use distinct
copies at repeated positions. Adding a set \(I\) of low small
items leaves \(e=D_r+D_I-q\) in \eqref{eq:offset}. For example,
when \(q=D_r\) and \(I\) is empty, the five deviations must sum
to at most zero if the filler has zero deviation.

The fillers and the items used to control their allocations form
a set \(\mathcal A\) of auxiliary items. Lemma~\ref{lem:auxiliary}
chooses their differences so that a set containing a gate can
come within \(1000(1+W_{\rm s})\) of \(T\) only through a specified
instruction. Their weights have a common scale \(\beta\), with
\(\sum_{j\in\mathcal A}w_jd_j=\beta T\).
At each pure report a nonnegative weighted sum \(\mathcal L_r\) of the
slacks of exact matches among auxiliary items satisfies
\[
 \sum_{j\in\mathcal A}w_jz_j
     =-\beta \mathcal L_r+\frac{\beta T}{T-D_r}\epsilon_r,\qquad
 \max_{j\in\mathcal A}|z_j|\le \mathcal P(\mathcal L_r+\epsilon_r).
\]
We use \(\mathcal P\) for a common polynomial upper bound in
the size parameter \(B_0\) of Lemma~\ref{lem:auxiliary} and
\(\log M\), independent of \(\beta\). We may enlarge this bound
to cover any of the finitely many estimates below. We can take \(B_0\) to
dominate the small differences, gate weights and their reciprocals,
instruction count and \(1/g\). We specify them all before choosing
\(\beta\) and \(M\).

Every low small item \(i\) can be combined with six auxiliary
items to make an exact match. Since
\(|\theta_r-1/2|\le(D_r/2+u(r))/(T-D_r)\), this gives
\begin{equation}\label{eq:smallcap}
 y_i(r)\le d_i/2+\mathcal P\delta_r,\qquad
 \delta_r=\mathcal L_r+\epsilon_r+(1+u(r))/M .
\end{equation}
The same error pays for a filler and a change of slope from \(1/2\)
to \(\theta_r\) on the small items in an instruction.

\subsection{Obtaining the Two Utility Increases}

We explain how the two marker allocations in \eqref{eq:target} arise.
For the reference table the auxiliary items have \(z_j=0\).
We specify gate deviations first at slope \(1/2\). At the true
reference slope we multiply them by \(\nu_r=2(1-\theta_r)\).
Indeed, Lemma~\ref{lem:small} gives \(1/2\le \theta_r\le3/4\) for large
\(M\). For a low small item,
\(\bar y_i-\theta_r d_i\le\nu_r(\bar y_i-d_i/2)\), and the right side
of \eqref{eq:offset} is at least \(\nu_r |e|/2\).
Thus every verified reference inequality at slope \(1/2\) survives
the change of slope.

\paragraph{The first marker.}
Use one gate type \(P\) of weight \(v_P=10w_X\).
For five copies of \(P\) prescribe exactly the offsets
\[
 2W,\qquad d_X+\ell,\qquad d_Y+\ell,\qquad d_X+d_Y+\ell
 \quad(\ell=0,100,\ldots,W).
\]
Let the unscaled target for one copy be
\(Z_P(00,S)=(W-D_S/2)/5\) and zero in the other states.
At \(00\), the offsets \(2W\) and \(d_X+D_S\), the latter with
\(X\) added, give respectively
\begin{equation}\label{eq:marker}
 5z_P\le W-D_S/2+\mathcal P\delta_r,\qquad
 5z_P+y_X(r)-d_X/2\le \mathcal P\delta_r .
\end{equation}
In all other states take \(q=D_r\) to obtain \(5z_P\le \mathcal P\delta_r\).
The eight copies together contribute \(v_Pz_P=2w_X(5z_P)\)
in deviations. A unit decrease in \(5z_P\) costs
twice what the seller could gain on \(X\). More precisely, at
\(00\) the change from the unscaled targets satisfies
\begin{equation}\label{eq:firstcost}
 v_P(z_P-Z_P)+w_X(y_X-A_S)
 \le -w_X(A_S-y_X)_+-5w_X|z_P-Z_P|+\mathcal P\delta_r .
\end{equation}
This follows from the first inequality of \eqref{eq:marker} for
\(y_X\le A_S\) and both inequalities for \(y_X>A_S\).
At \(01\), replace \(A_S\) on the left by \(d_X/2\) and drop the
shortfall term by \eqref{eq:smallcap}. At \(10\) and \(11\), omit
both terms involving \(X\) since it is high.

For feasibility at \(00\), first omit \(X\). Adding any other low
small items cannot tighten the original bound on \(\sum y_i\),
since they have zero target allocation and \(C\) is nondecreasing.
The nearest offset to \(D_S\) is \(2W\). If \(X\) is added,
\(5Z_P+A_S-d_X/2=0\) and every other small deviation is nonpositive.
In the remaining states all terms on the left of \eqref{eq:offset}
are nonpositive at the reference slope.

\paragraph{The second marker.}
The difference \(D_S\) alone need not identify which items are
high. We need \(B_S\) to depend on the whole report. In state \(10\)
we can test whether a low item with a prescribed difference is
available to complete a match. Distinct differences and
\(\max_i d_i<2\min_i d_i\) among ordinary items make this test
specific to one item. The test would be unreliable if the seller
could relax its bound by delivering the tested item less often
at little cost.

\subsection{Computing a Delivery Probability from a Report}\label{sec:tool}

We can use the same tests for many functions of the report.
The next result concerns the bounds on joint deviations out of a
pure report. Whether the resulting deliveries are compatible with
the utilities at \emph{other} pure reports is a separate question,
answered here by Lemma~\ref{lem:small}.

Keep the ordinary items, the marker differences and the weights as
above. In state \(10\) let \(\mathcal I_r\) consist of \(Y\) and the
ordinary items reported low. In the other states let
\(\mathcal I_r=\varnothing\). For a function \(F\) of the high set
\(S\), prescribe the following deliveries in units of value at \(10\).
\[
 \bar y_i(r)=d_i/2-2td_i\quad(i\in\mathcal I_r\setminus\{Y\}),
 \qquad \bar y_Y(r)=d_Y/2-cF(S),\qquad t=c/2^a .
\]
As in the preceding subsection, assume that all low small allocations
are between zero and half their differences and that the reference
slope lies in \([1/2,3/4]\).

\begin{theorem}[Incentive constraints for a Boolean circuit]\label{thm:program}
Suppose a polynomial-size Boolean circuit of bounded fan-in and
fan-out and logarithmic depth computes \(F(S)\in[0,1]\) exactly
with logarithmically many binary digits. Sizes are measured in
\(N+W+d_Y+2\). The circuit uses only the ordinary report bits
and is given before the choice of \(c,d_X,p_X\).

In polynomial time we can choose \(c=2^{-h}\) for an odd
\(h=O(\log(N+W+d_Y+2))\) independently of \(d_X,p_X\) and construct
instructions for Lemma~\ref{lem:auxiliary} once \(d_X\) is given.
The new gate types \(\mathcal G\) have positive weights \(v_j\)
with polynomially bounded magnitudes and reciprocals. Their targets
\(Z_j(r)\in[-1,1]\) are computable in polynomial time and depend
only on \(D_r\) outside state \(10\).

With gate deviations \(\nu_r Z_j(r)\) and zero auxiliary deviations,
the prescribed allocations satisfy every joint bound
\eqref{eq:offset} involving the new gates. For any competing table
after averaging over copies, at every pure report,
{\boldmath
\begin{equation}\label{prog:bridge}
\begin{aligned}
 &\sum_{j\in\mathcal G}v_j\bigl(z_j-Z_j(r)\bigr)
    +\sum_{i\in\mathcal I_r} w_i\bigl(y_i(r)-\bar y_i(r)\bigr)\\
 &\qquad\le \mathcal P(B_0,\log M)\delta_r
 -\frac18\left(
     \sum_{j\in\mathcal G}v_j|z_j-Z_j(r)|
     +\sum_{i\in\mathcal I_r}w_i|y_i(r)-\bar y_i(r)|
             \right).
\end{aligned}
\end{equation}}
\end{theorem}

\begin{proof}[Proof idea]
A low report makes a particular joint deviation available. We use
it to force the corresponding input bit to zero. To compute the
NOR of two bits \(v,v'\) we impose the bounds \(1-v\) and \(1-v'\)
on a new gate. Its largest allowed value is one exactly when
both inputs are zero. We assign weights from the output back to
the inputs so that understating a gate costs more than it can earn
at later gates. Logarithmic depth keeps these weights polynomial.
Appendix~\ref{sec:program} gives the construction and proves
\eqref{prog:bridge}.
\end{proof}

\paragraph{Application to the second marker.}
We take \(F(S)=1/2-f(S)/c\), which lies in \([1/2,1]\) by
\eqref{eq:quadratic}. Substitution gives
\[
 F(S)=\frac12+\frac{D_S}{2^a}
                 -\frac{\Delta\,s^\top Qs}{2^{a+b}} .
\]
This expression is independent of \(c\). After clearing the
denominator, its numerator is a sum of polynomially many integer
multiples of bits and products of two bits. All partial sums have
logarithmic bit length. We copy the inputs by balanced trees and
use \technique{carry-save addition} on positive and negative terms
separately. Each round of full adders reduces three summands to
two in constant depth. Ordinary carry propagation for the final
addition and subtraction still gives logarithmic depth.

The prescribed \(y_Y\) is now \(B_S\). At \(10\),
\eqref{prog:bridge} deducts at least \(w_Y/8\) per unit of
shortfall in \(y_Y\), in addition to the penalties on all the
gate errors. At \(11\) the inequality leaves the ordinary
deliveries free for Lemma~\ref{lem:clique}.

At the reference table all these instructions hold, including
when the buyer adds any set of small items. The deviations have
magnitude at most \(1+W_{\rm s}\). The separation in
Lemma~\ref{lem:auxiliary} now covers all sets outside the
instructions, since forty large items already sum to at least
\(T\). The large allocations lie in their boxes for large \(M\).
Thus in the absence of a clique the pure reports satisfy both
their mutual incentive constraints and \eqref{eq:offset} for
every set of low items.

%% file: figures/utility-bounds.tex
\begin{tikzpicture}[font=\footnotesize,inner sep=0pt]
  \definecolor{otblue}{gray}{.10}
  \definecolor{otorange}{gray}{.42}
  \definecolor{otteal}{gray}{.68}
  \definecolor{otpurple}{gray}{.42}
  \definecolor{otgray}{gray}{.68}
  \def\unitH{2.20}
  \def\reportD{.66}
  \def\reportU{.18}
  \def\axisHeight{3.42}
  \def\axisWidth{6.32}
  \def\panelWidth{7.10}
  \def\panelGap{.85}
  \def\offsetRange{4.40}
  \def\titleY{3.80}
  \def\tickY{-.38}
  \def\captionY{-.82}
  \def\leftTitle{Bounds on utility}
  \def\rightTitle{Upper bound on \(\sum_{j\in B}z_j\)}
  \pgfmathsetmacro{\slopeR}{(1-\reportU)/(2-\reportD)}
  \pgfmathsetmacro{\halfPanel}{.5*\panelWidth}
  \pgfmathsetmacro{\rightX}{\axisWidth+\panelGap+\halfPanel}
  \pgfmathsetmacro{\leftX}{\axisWidth-\halfPanel}
  \tikzset{
    every node/.style={text=otblue},
    header/.style={font=\small,anchor=base},
    axis/.style={draw=otorange,line width=.48pt,
                 -{Stealth[length=4.4pt,width=4pt]}},
    guide/.style={draw=otgray,line width=.46pt,dash pattern=on 2pt off 1.6pt},
    bound/.style={draw=otblue,line width=.9pt,line join=round},
    point/.style={circle,fill=otblue,minimum size=4.3pt},
    tick/.style={anchor=base},
    axislabel/.style={anchor=base},
    secant/.style={draw=otpurple,line width=.83pt,
                    dash pattern=on 3.5pt off 1.6pt}
  }
  \node[header] (utilityTitle) at (\leftX,\titleY)
       {\textbf{(a)}\enspace\leftTitle};
  \coordinate (origin) at (0,0);
  \coordinate (lowerKink) at (\unitH,0);
  \coordinate (upperKink) at (2*\unitH,\unitH);
  \coordinate (report) at (\reportD*\unitH,\reportU*\unitH);
  \coordinate (commonEnd) at (2.45*\unitH,1.45*\unitH);
  \fill[otgray!23] (origin) -- (lowerKink) -- (upperKink) -- (0,\unitH) -- cycle;
  \draw[axis] (origin) -- (\axisWidth,0);
  \draw[axis] (origin) -- (0,\axisHeight);
  \draw[guide] (origin |- report) -- (report) -- (origin -| report);
  \draw[guide] (upperKink) -- (origin -| upperKink);
  \draw[bound] (origin) -- (lowerKink)
        -- node[pos=.54,below right=2pt] (lowerLabel) {\(L\)} (upperKink)
        -- (commonEnd);
  \node[right=4pt] (commonLabel) at (commonEnd) {\(L=C\)};
  \draw[bound] (0,\unitH) -- node[pos=.30,above=3pt] (upperLabel) {\(C\)} (upperKink);
  \draw[secant] (report) -- node[pos=.40,sloped,above=3pt] (slopeLabel)
        {slope \(\theta_r\)} (upperKink);
  \draw[secant] (upperKink) -- (2.45*\unitH,{\unitH*(1+.45*\slopeR)});
  \node[point] (start) at (report) {};
  \node[point] (contact) at (upperKink) {};
  \node[left=4pt] (reportUtility) at (origin |- report) {\(u(r)\)};
  \node[left=4pt] (thresholdUtility) at (0,\unitH) {\(H\)};
  \node[tick] (zeroTotal) at (0,\tickY) {\(0\)};
  \node[tick] (reportTotal) at (\reportD*\unitH,\tickY) {\(D_r\)};
  \node[tick] (halfTotal) at (\unitH,\tickY) {\(H\)};
  \node[tick] (thresholdTotal) at (2*\unitH,\tickY) {\(T\)};
  \node[axislabel] (totalAxis) at (\leftX,\captionY) {Total value difference \(D_S\)};
  \begin{scope}[xshift=\rightX cm]
    \node[header] (offsetTitle) at (0,\titleY)
          {\textbf{(b)}\enspace\rightTitle};
    \coordinate (match) at (0,0);
    \coordinate (negativeEnd) at (-.87*\halfPanel,\offsetRange*\slopeR);
    \coordinate (positiveEnd) at (.87*\halfPanel,{\offsetRange*(1-\slopeR)});
    \draw[axis] (-\halfPanel,0) -- (\halfPanel,0);
    \draw[axis] (match) -- (0,\axisHeight);
    \draw[bound] (negativeEnd)
          -- node[pos=.44,sloped,above=4pt] (negativeLabel) {\(-\theta_r e\)} (match)
          -- node[pos=.58,sloped,above=4pt] (positiveLabel) {\((1-\theta_r)e\)} (positiveEnd);
    \node[point] (exactMatch) at (match) {};
    \node[tick] (zeroOffset) at (0,\tickY) {\(0\)};
    \node[axislabel] (offsetAxis) at (0,\captionY) {Offset \(e=D_r+D_B-T\)};
  \end{scope}
\end{tikzpicture}

%% file: comparison.tex
\section{Comparing Revenues}\label{sec:comparison}

We now add the costs of changing utilities and deliveries.
We must avoid charging twice for the same loss. First we compare the
contributions of the pure reports. We then include every report
with a high large item. Even one such item can matter, since its
value difference grows with \(M\).

\subsection{The Contribution of Pure Reports}

Let \(\mathcal B\) be the set of all large items and put
\[
 A=\sum_{j\in\mathcal B}w_jd_j,\qquad
 \lambda=A/T-\kappa .
\]
We choose this coefficient in \eqref{eq:objective} to cancel the
effect of utility on the proportional part of the large allocations.
Indeed,
\begin{equation}\label{eq:cancel}
 \lambda u(r)+\theta_r A
   =\frac{AH}{T-D_r}
       -\left(\kappa+\frac{AD_r}{T(T-D_r)}\right)u(r).
\end{equation}
The last term in parentheses is nonnegative and its contribution
at the reference table is at most \((1+\beta)\mathcal P/M\) in absolute
value, since \(A/T\le\beta+\sum_{j\in\mathcal G\cup\{P\}}v_j\).

Write \(V_0\) for the conditional mean of the objective on the pure
reports. In each sum over low small items below, \(i\) ranges over
the ordinary items and the two markers. Compare \(V_0\) with
\begin{equation}\label{eq:reference}
 R_*=\E_r\left[
 \frac{AH}{T-D_r}-\kappa\bar u(r)
 +\sum_{j\in\mathcal G\cup\{P\}}v_j Z_j(r)
 +\sum_{\text{low small }i}w_i\bar y_i(r)\right].
\end{equation}
This number is defined on every graph. We can evaluate the
integrand on any given report without knowing whether the graph
contains a \(k\)-clique.

With no \(k\)-clique the reference table constructed in
Section~\ref{sec:markers} gives
\begin{equation}\label{eq:purelower}
 V_0\ge R_*-(1+\beta)\mathcal P/M .
\end{equation}
Besides the last term of \eqref{eq:cancel}, the only change is
the factor \(\nu_r\) on the gates. It differs from one by
\(O(W_{\rm s}/M)\).

For the upper bound retain the total absolute change in gate
deviations
\[
  H_r^g=\sum_{j\in\mathcal G\cup\{P\}}|z_j-Z_j(r)|.
\]
We need this term later because a mechanism that loses on pure
reports can gain on reports with high large items.

\begin{lemma}\label{lem:pure}
Suppose the graph has a \(k\)-clique. For sufficiently large
\(\beta\) and \(M\) in the order specified below, every averaged
table for \(\Phi_\eta\) satisfies
\begin{equation}\label{eq:pureupper}
\begin{aligned}
 V_0-R_* \le {}&
   -p_X g/2+\rho(d_Y+W)^2
   -\E_r\left[\beta \mathcal L_r/2+H_r^g/\mathcal P\right]\\
 &-\frac{\kappa}{2}\E_r|u(r)-\bar u(r)|
   +(1+\beta)\mathcal P\E_r[\epsilon_r+(1+u(r))/M].
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For each ordinary set \(S\), denote the shortfalls of the marker
allocations by
\[
 a_S=(A_S-y_X(00,S))_+,\qquad b_S=(B_S-y_Y(10,S))_+ .
\]
Write \(e_S=u(10,S)-A_S\) and \(h_S=u(11,S)-A_S-B_S\).
Participation at \(00\) and the deviations that hide first \(X\)
and then \(Y\) give
\begin{equation}\label{eq:negative}
 (e_S)_-\le a_S,\qquad (h_S)_-\le a_S+b_S .
\end{equation}

\proofstep{Counting the changes once}
Equation~\eqref{eq:cancel} gives the net utility charge. The
auxiliary items contribute at most \(-\beta \mathcal L_r+2\beta\epsilon_r\)
by \eqref{aux:stability}. The remaining large items are covered
by \eqref{eq:firstcost} and \eqref{prog:bridge}. Together they
retain a charge of at least \(H_r^g/\mathcal P\) because inverse gate
weights are polynomially bounded. The terms \(\mathcal P\delta_r\) in
these comparisons have coefficients independent of \(\beta\).
We choose \(\beta\) large enough to pay their \(\mathcal L_r\) terms from
\(\beta \mathcal L_r/2\).

The first marker comparison includes \(X\) whenever low.
The second includes \(Y\) and every low ordinary item at \(10\).
When \(X\) is low the remaining small allocations contribute at
most \(\rho(d_Y+W)^2\) in expectation, even at full delivery.
At \(11\) apply Lemma~\ref{lem:clique} with
\(b_0=d_X/2-W+d_Y/2-c/2\). Independence leaves the ordinary
distribution unchanged. This gives the loss \(p_X g/2\) and
a possible gain \(p_X W\E_S|h_S|\).

\proofstep{Paying for lower utility}
The \(00,01,10,11\) states have probabilities
\(\rho/2,\rho/2,p_X/2,p_X/2\). After factoring \(p_X/2\) out of the
contribution of the last two states and both marker shortfalls,
the terms still to bound are
\[
 2W|h_S|-\kappa(e_S+h_S)
 -\rho d_X a_S-(d_Y/16)b_S .
\]
By \eqref{eq:negative}, replacing the signed utility errors by
absolute errors in the negative term costs at most
\(4\kappa a_S+2\kappa b_S\). Since \(\rho d_X\ge100\kappa\),
\(d_Y/16>4\kappa\) and \(\kappa=100W\), the expression is at
most \(-\kappa(|e_S|+|h_S|)/2\). In states \(00,01\) utility is
nonnegative and its target is zero. These estimates give
\eqref{eq:pureupper}.
\end{proof}

\subsection{Including Every Report}

Let \(P_{\rm low}\) be the probability that all large items are low.
Put \(K=1+|\lambda|+W_{\rm s}+\sum_{j\in\mathcal B}w_j\).
For \(M\ge10K\) we have \(P_{\rm low}\ge1/2\).
After dividing \(\mathcal V\) by \(P_{\rm low}\), the contribution
from pure reports is \(V_0\). What should we add to it?

If just one large item is high, its probability is small but the
payment can be large. We keep the optimum \(J\) of the rational
linear program \eqref{ext:lp} in Appendix~\ref{sec:extension}.
It has one row of allocations for each possible high large item.
The program omits the small items. To control this omission, write
\[
 E_r=|u(r)-D_r/2|+\max_{j\in\mathcal B}|y_j(r)-d_j/2|.
\]
Lemma~\ref{lem:extension} shows that the contribution of all
nonpure reports differs from \(J\) in the needed directions by
an error of order \(K^2/M\) times a bound on these deviations,
plus the cost of the average upper violation. For the lower bound
the lemma extends the prescribed offers by letting the buyer
choose among them and the offers from the linear program.
For the upper bound it compares any feasible table with the
same program, including the case of arbitrarily large \(E_r\).

\begin{proposition}\label{prop:gap}
The differences, probabilities, \(T,\lambda,\eta\) and the program
for \(J\) can be constructed in polynomial time so that
{\boldmath
\begin{equation}\label{eq:gap}
\begin{aligned}
 \Phi/P_{\rm low} &\ge R_*+J-g/10
   &&\text{if the graph has no \(k\)-clique},\\
 \Phi_\eta/P_{\rm low} &\le R_*+J-g/3
   &&\text{if the graph has a \(k\)-clique}.
\end{aligned}
\end{equation}}
The sum of all differences, \(T,|\lambda|,1/\eta,1/g\), and the
absolute value of the integrand of \eqref{eq:reference} are
polynomially bounded in \(n\).
\end{proposition}

\begin{proof}
With no clique, the reference table satisfies the hypotheses for
extension. Indeed \eqref{eq:offset} gives \eqref{ext:pure}, and
\(\max_r E_r\le \mathcal P\) since \(d_j|\theta_r-1/2|=O(W_{\rm s})\) on
the reference table. Combining \eqref{eq:purelower} and
\eqref{ext:lower} gives the first bound up to a loss of
\[
 \frac{(1+\beta)\mathcal P+300K^2(K+\mathcal P)}{M}
\]
from \(R_*+J\).

With a clique, \eqref{aux:stability} and
\(d_j|\theta_r-1/2|=O(W_{\rm s}+u(r))\) give
\[
 E_r\le \mathcal P(1+u(r)+\mathcal L_r+\epsilon_r+H_r^g).
\]
Apply \eqref{ext:upper} and \eqref{eq:pureupper}. The contribution
beyond \(V_0+J\) is bounded above by
\[
 \frac{300K^2}{M}
 \left(K+\mathcal P\E_r[1+u(r)+\mathcal L_r+\epsilon_r+H_r^g]\right)
 +2|\lambda|\eta .
\]
In both estimates we can use
\(u(r)\le W_{\rm s}+|u(r)-\bar u(r)|\). The three negative terms
in \eqref{eq:pureupper} now pay for all terms involving \(\mathcal L_r\),
\(H_r^g\) and the absolute utility error once their positive
coefficients are at most \(\beta/2,1/\mathcal P,\kappa/2\), respectively.

\proofstep{Order of choices}
Choose the ordinary items, \(Y\), the circuit precision \(c\), then
\(X\), the gate weights and the instructions. Enlarge \(B_0\) as in Lemma~\ref{lem:auxiliary}
to cover these data as well as \(n\) and \(1/g\). Take \(\beta\) to be a
sufficiently large fixed power of \(B_0\). Next take \(M=2^\ell-1\)
with \(\ell\) the next multiple of four above a sufficiently large
constant times \(\log_2 B_0\). These choices first ensure
Lemma~\ref{lem:auxiliary} and the bound in Lemma~\ref{lem:pure},
then \(M\ge10K\), \(W_{\rm s}+\mathcal P\le M/10\), and the three
coefficient bounds above. Indeed \(K\) is polynomially bounded in
\(B_0,\beta,\log M\), and every fixed power of \(\log M\) is
eventually smaller than \(B_0\). We can make the remaining terms
divided by \(M\) sum to at most \(g/100\) on either side.

By \eqref{ext:rare}, \(\E_r\epsilon_r\) is at most \(\eta\) times
a polynomial in \(M\), since there are polynomially many
sets of at most \(42\) items and all high probabilities are at
least inverse polynomial. Choose \(\eta\) a sufficiently high
fixed inverse power of \(M\) to make the remaining errors at most
\(g/100\). The choices work for all large \(n\), and finitely many
smaller graphs can be handled directly. All lists and the program
for \(J\) have polynomial size, with polynomial bit lengths.
Equation~\eqref{eq:reference} gives the asserted sample bound.
Since \(p_X\ge0.9\) and \(\rho(d_Y+W)^2\le g/10^4\), the loss on
the clique side is at least
\[
 p_X g/2-\rho(d_Y+W)^2-2g/100\ \ge\ g/3 .\qedhere
\]
\end{proof}

\Needspace{21\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We decide whether the given graph contains a \(k\)-clique.
Apply Lemma~\ref{lem:layer} to Proposition~\ref{prop:gap}. By
\eqref{eq:reduce} and \eqref{eq:gap},
{\boldmath
\[
 \frac{R-b}{aP_{\rm low}}-R_*-J
 \begin{cases}
    \ge -g/10 &\text{without a \(k\)-clique},\\
    \le -g/3 &\text{with a \(k\)-clique}.
 \end{cases}
\]}
Compute \(a,b,P_{\rm low}\) and \(J\) exactly. With the assumed
FPTAS, Lemma~\ref{lem:readout} estimates \(R\) within
\(aP_{\rm low}g/40\). Independently sample the integrand of
\eqref{eq:reference} on pure reports to estimate \(R_*\) within
\(g/40\). \technique{Hoeffding's inequality} and the polynomial bounds in the
proposition give polynomial expected time with each failure
probability at most \(1/12\).

Compare the resulting estimate with \(-g/5\), declaring a clique
below the threshold. The total error on success is at most \(g/20\).
Stop the computation after twelve times a polynomial upper bound
on its expected running time. \technique{Markov's inequality} adds at most
\(1/12\) to the error probability. This gives a bounded-error
polynomial-time algorithm for the NP-complete clique problem
\cite{karp72}, proving \(\mathrm{NP}\subseteq\mathrm{BPP}\).
\end{proof}

%% file: consequences.tex
\section{Two Consequences of the Reduction}\label{sec:consequences}

\subsection{How Fast Must the Cost of Accuracy Grow?}

Write \(L\) for the total input length, including the requested
precision. Suppose a scheme meeting the revenue and feasibility
requirements of Theorem~\ref{thm:main} takes expected time at most
\(L^{O(1)}f(1/\varepsilon)\) for construction and for each draw.

\begin{corollary}\label{cor:time}
Suppose some language in \(\mathrm{NP}\) has no bounded-error
randomized algorithm taking expected time \(2^{n^{o(1)}}\) on
inputs of length \(n\). For each such scheme there is a constant
\(\delta>0\) such that
{\boldmath
\[
 f(q)\ge 2^{q^\delta}\qquad\text{for infinitely many integers }q.
\]}
This holds already for two values per item.
\end{corollary}

\begin{proof}
Reduce the language to the clique problem. In the proof of
Theorem~\ref{thm:main} we take \(\tau=aP_{\rm low}g/80\) in
Lemma~\ref{lem:readout}. The input lengths, \(1/\tau\), the sum of
the high values and the number of calls are polynomially bounded
in \(n\), by Proposition~\ref{prop:gap} and Lemma~\ref{lem:layer}.
The estimate works at any smaller relative loss. We can therefore
use \(q=n^d\) and \(\varepsilon=1/q\) in every call, for a fixed
integer \(d\) and all sufficiently large \(n\).

Before the final time cutoff the decision algorithm has error at
most \(1/6\) and expected time \(n^{O(1)}(1+f(n^d))\).
If the conclusion failed, \(f(q)<2^{q^\delta}\) would hold
eventually for each \(\delta>0\). This one algorithm would then
take expected time \(2^{n^{o(1)}}\).
\end{proof}

The exponent may depend on the scheme. The time assumption gives
no bound on the spacing of the hard input lengths.

\subsection{How Accurate Must the Incentives Be?}\label{sec:regret}

Suppose a buyer can gain a little by deviating. For type \(B\),
let \(\xi(B)\) be the largest gain over truthful reporting from
any report in~\eqref{eq:ic} or from walking away. Truthful reporting
is itself allowed. We bound the mean of these maxima, so the best
deviation can differ across types.

\begin{corollary}\label{cor:regret}
Fix any constant \(s>0\). Theorem~\ref{thm:main} still holds if
we restrict inputs to \(\sum_i(a_i+d_i)\le1\) and replace exact
truthfulness and participation by \(\E_B\xi(B)\le\zeta\), where \(\zeta\) is
any one of \(m^{-s},L^{-s},\varepsilon^s\). Revenue is evaluated at truthful
reports against the exact optimum \(R\).
\end{corollary}

\begin{proof}
We first bound how much extra revenue the seller can earn.
Suppose \(\E\xi\le\zeta\) and write \(r\) for truthful revenue.
We apply the \technique{price discount} to the mean gain from
deviation as in Rahme, Jelassi, and
Weinberg~\cite[Appendix~C, Lemma~1]{rjw21}. We include the outside
option and multiply all expected prices by
\(1-\alpha\), where \(0<\alpha<1\). If a buyer switches from her
truthful option of price \(p\) to a best option of original price
\(p'\), optimality gives \(\alpha(p-p')\le\xi(B)\).
These choices form an exactly feasible mechanism. Consequently
\[
 (1-\alpha)(r-\zeta/\alpha)\le R,\qquad
 r\le R+2\sqrt{R\zeta}+\zeta ,
\]
where we minimize over \(\alpha\), taking limits at zero or one
if needed. We never have to compute the discounted menu.

\proofstep{Using the same delivery samples}
In Lemma~\ref{lem:readout} the price adjustment preserves every
utility difference, including the comparison with exit. The
adjusted mechanism at the neighboring point therefore satisfies
the same bound on \(\E\xi\). Put \(V=1+\sum_i(a_i+d_i)\) for
the unscaled instance. Choose the requested loss and the allowed
mean gain small enough that
\[
 \varepsilon V\le \tau/(4l),\qquad
 2\sqrt{V\zeta}+\zeta\le \tau/(4l).
\]
Their reciprocals need only be polynomial in the graph size.
On moving a mechanism from one endpoint to the other, the revenue
at the starting point falls short of its optimum by at most
\(\tau/(4l)\) and the adjusted revenue exceeds the other optimum
by at most \(\tau/(4l)\). Applying this comparison in both
directions gives exactly the bounds preceding~\eqref{eq:interpolate}.

\proofstep{Obtaining the required accuracy}
Divide all values by \(V\) before each call. Multiplying payments
back by \(V\) preserves relative revenue and multiplies the gain
from any deviation by \(V\). For the guarantee \(\varepsilon^s\)
we can request a smaller inverse-polynomial loss so that
\(V\varepsilon^s\le\zeta\).

For the two input-size guarantees, add \(q\) independent items
to every unscaled market, each worth zero or \(1/q\) with equal
probabilities. Take a polynomially large integer \(q\) with
\(Vq^{-s}\le\zeta\). Both the new item count and the input length
are at least \(q\), and the new total high value is at most \(V\).

The new exact optimum at each \(z\) is \(R(z)+1/2\).
Separate sales of the new items attain the increase. For the upper
bound we use the marginal mechanism of Hart and
Nisan~\cite[Lemma~8]{hn17}. We fix the new items' values and
reports at the same vector. From each payment we deduct the
expected value of the new items delivered. This leaves a feasible
mechanism for the original items, whose distribution is unchanged
by independence. The mean deduction is at most \(1/2\).
Thus the increase cancels between the endpoints. The added items
have low value zero, so they contribute nothing to the observed
surcharges. The test in Theorem~\ref{thm:main} applies unchanged.
\end{proof}

%% file: upper.tex
\section{Upper Bounds on the Cost of Accuracy}\label{sec:upper}

For the two-point inputs of the reduction we can also bound the
cost of accuracy from above. The key is to preserve what a buyer
can gain by hiding several high values within a single group.

\begin{theorem}[Two values per item]\label{thm:binaryupper}
For independent two-point item values, we can construct a feasible
mechanism earning at least \((1-\varepsilon)R\) and draw an outcome
on any report in expected time
{\boldmath
\[
 L^{O(1)}2^{O(\varepsilon^{-10})}.
\]}
\end{theorem}

We round the differences \(d_i\) and the ratios of low values
to high probabilities. Within a group with common rounded data,
a single high item can then represent the group. The same random
choice of its identity works in every incentive constraint.
Appendix~\ref{app:binaryupper} reduces the problem to a linear
program on \(O(\varepsilon^{-10})\) items. Together with
Corollary~\ref{cor:time}, this bounds the cost on two-point
inputs between exponentials of two powers of \(1/\varepsilon\)
along an infinite sequence of precisions.

For more than two values, the identity of a high item can depend
on how high its value is. We group items by how much expected value
they contribute at each scale. We use the position sampling of
\cite[Lemmas~4 and~5]{lsx26} within these groups.

\begin{theorem}[Finite lists of values]\label{thm:finiteupper}
For independent item values given by finite lists of nonnegative
rationals with rational probabilities, the same revenue and
feasibility guarantees hold in expected time
\[
 L^{O(1)}\exp\!\big(\exp(\operatorname{poly}(1/\varepsilon))\big).
\]
If each list has at most \(k\) values, the expected time is at most
\(L^{O(1)}\exp((2(k+1)/\varepsilon)^{O(k)})\).
Both bounds cover construction and a draw on any report.
\end{theorem}

With at most \(k\) values per item we can give each item its own
empty interval. For unrestricted lists we use one interval with
little expected value across all items. Its endpoints can be much
smaller, accounting for the extra exponential (Appendix~\ref{app:finiteupper}).

\section{Conclusion}\label{sec:conclusion}

For any fixed number of values per item, a single exponential in
a power of \(1/\varepsilon\) suffices. Under the time assumption of
Corollary~\ref{cor:time}, some positive power is necessary already
for two values at infinitely many precisions. Whether a single
exponential suffices for all finite lists remains open.

%% file: layer.tex
\section{Embedding the Utility Bounds in an Auction}\label{sec:layer}

The seller in the original problem faces no constraint of the form
\eqref{eq:band}. We add items whose contribution to revenue depends on
how closely the buyer's utility follows a prescribed threshold. We can
then change the objective on one set of reports while keeping the
utility bounds there.

\begin{lemma}\label{lem:layer}
Suppose the differences \(d_i\) and \(T=2H\) are positive integers.
Write \(W=\sum_i d_i\). For rational \(\lambda,\eta\) with \(0<\eta<1\),
we can construct an auction instance with independent two-point values
and compute rationals \(a>0\) and \(b\) such that its optimal revenue
\(R\) satisfies
{\boldmath
\begin{equation}\label{layer:interval}
             \Phi\ \le\ \frac{R-b}{a}\ \le\ \Phi_\eta .
\end{equation}}
The running time, the sum of the high values, and \(1/a\) are
polynomially bounded in the input length, \(W,T,|\lambda|\), and
\(1/\eta\).
\end{lemma}

\begin{proof}
We use two groups of items with consecutive value differences.
Their high counts determine a threshold for the original items.
One group lets us put a revenue loss on either side of the threshold.
The other lets us distinguish sums just one unit apart.
We add one more item whose high value is rare. When it is low, the
threshold fixes utility up to an error we can charge to revenue.
When it is high, we can choose the coefficient of utility in
\eqref{eq:objective} at threshold \(T\). The coefficients at all other
thresholds will favor one of the two bounds.

\subsection{Choosing the Threshold}

In this appendix the original items are all the items in
\eqref{eq:objective}, including the large items. We keep their
differences and probabilities and choose their low values below.
The parameters of the two new groups are local to this proof. Let \(\mu=\E D_S\).
To make each group item outweigh all the original items together,
we take
\[
 D=\lceil 100(1+W+T+|\lambda|)\rceil .
\]
The two groups have differences \(D\) and \(D+1\), respectively.
Each item is high with probability \(1/2\). For the second group we use
\(N_1=16D^4\) items so that its high count is nearly uniform modulo
\(D\). For the first we need a much larger number to make the local
binomial probabilities nearly constant. We take
\[
 N=10^4(1+N_1+D)^2,\qquad N_0=N^{20}
\]
and use \(N_0\) items in the first group. Denote the two high counts
by \(j,k\), respectively.

\proofstep{Choosing a point in the left tail}
We want the coefficient of utility to change sharply when the
threshold moves one unit. For this we use a point of small but
inverse polynomial probability. Let \(r\) be the least positive
integer with
\(\Pr(j=N_0/2-r)\le N^{-6}/\sqrt{N_0}\).
Write \(j_0=N_0/2-r\), let \(\pi_0=\Pr(j=j_0)\), and let
\(Q=\Pr(j\ge j_0)\). The threshold left for the original items
after observing the two counts is
\begin{equation}\label{layer:t}
 t=T-D(j-j_0)-(D+1)(k-N_1/2).
\end{equation}
Write \(\rho_t\) for the probability of each threshold. In particular
\(\rho_T\ge\pi_0/(N_1+1)\) by taking both counts at their reference
values.

We set the low value of a first-group item to \(qD\). The choice of
\(q\) centers a tail sum halfway between the strict and weak threshold
tests. With \(\xi=(T-\mu)/D+1/2\), take
\[
 q=\frac{Q-\pi_0\xi}{\pi_0(j_0+2r\xi)},\qquad \sigma=1+2qr .
\]
The ratio of low value to difference is \(q(D+1)/D\) in the second
group. On original item \(i\) we set this ratio to \(\kappa p_i d_i\),
where the scale \(\kappa\) and the change \(c\) in the utility
coefficient per unit of threshold are
\[
 \kappa=\frac{\pi_0\sigma}{D Q},\qquad c=\frac{2q}{\kappa D}.
\]

We record the bounds that make \(c\) large. The central binomial
probability lies between \(1/(2\sqrt{N_0})\) and \(1/\sqrt{N_0}\),
by induction over even sizes. At distance \(v\le\sqrt{N_0}/4\) from
the center the ratio to this probability is at least \(1-4v^2/N_0\),
by multiplying adjacent ratios. \technique{Hoeffding's inequality} gives the
upper bound on \(r\), and the last step to \(j_0\) loses at most
half the mass. Thus
\[
 \frac{\sqrt{N_0}}4\le r\le 4\sqrt{N_0}\log N,\qquad
 \frac1{2N^6\sqrt{N_0}}\le\pi_0\le\frac1{N^6\sqrt{N_0}} .
\]
Since \(Q\ge1/2\) and \(0<\xi<1\), substitution gives
\begin{equation}\label{layer:scale}
 \frac{N^6}{2\sqrt{N_0}}\le q\le\frac{6N^6}{\sqrt{N_0}},
 \qquad
 100D<\frac{N^6}{12\log N}\le
 c=\frac{2Q}{\pi_0(1/q+2r)}\le8N^6 .
\end{equation}

\subsection{The Revenue Loss from Moving Utility}

First consider the original items and the two groups alone. We
normalize high allocations as in \eqref{eq:binary}. We use \technique{symmetrization}
over permutations within each group. This preserves
the prior, revenue and all incentive constraints, so we index reports
by \(S,j,k\). Let \(F_{\rm base}\) be the revenue in
\eqref{eq:revenue} less the contribution of high items, and
\(F_{\rm base}^*\) its maximum. We claim that for
\(u^*=(D_S-t)_+\) we have
\begin{equation}\label{layer:loss}
 F_{\rm base}\le F_{\rm base}^*-\tau\E|u-u^*|,\qquad
 \tau=\frac{\pi_0\sigma}{8D},
\end{equation}
with the maximum attained at \(u^*\) by setting each low item's
scaled allocation equal to the utility increment from raising it.
The positive part has increasing increments, so this rule
meets all joint constraints in \eqref{eq:binary}.

\proofstep{The two tail sums}
Replacing each low allocation by its single-item upper bound in
\eqref{eq:revenue} gives \(F_{\rm base}\le\E[\Gamma u]\), with equality
for the proposed rule. An item with low value to difference ratio
\(v\) contributes \(-v\) to the coefficient when low and
\(v(1-p_i)/p_i\) when high. Thus, for \(h=j-j_0\) and
\(\ell=k-N_1/2\), the coefficient is
\[
 \Gamma(h,k)=-\sigma+2qh+2q(1+1/D)\ell+\kappa(D_S-\mu).
\]
We fix \(S\) and sum over \(j\) in each column \(k\).
Write \(P_h=\Pr(j=j_0+h)\) and
\(\mathcal T_k(z)=\sum_{h\ge z}P_h\Gamma(h,k)\).
For \(A=20(1+N_1+D)\) and integer \(|z|\le A\), we have
\begin{equation}\label{layer:tail}
 \left|\frac{\mathcal T_k(z)}{\pi_0\sigma}
   -\left(z-\xi+c(1+1/D)\ell+\frac{D_S-\mu}{D}\right)\right|
 <\frac1{100D}.
\end{equation}
At zero, the \technique{binomial tail identity}
\(\sum_{h\ge0}(2h-2r)P_h=j_0\pi_0\) follows by \technique{telescoping}.
Our choice of \(q\) gives \(qj_0\pi_0-Q=-\xi\pi_0\sigma\), so the
error is zero there. In the window \(|h|\le A\), adjacent mass
ratios differ from one by at most \(40\log N/\sqrt{N_0}\).
Multiplying the ratios and using \(q/\sigma\le 1/(2r)\) gives
\[
 \left|P_h/\pi_0-1\right|\le 100A\log N/\sqrt{N_0},
 \qquad
 \left|\Gamma(h,k)/\sigma+1\right|\le40A/\sqrt{N_0}.
\]
Summing the error in at most \(A\) steps gives \eqref{layer:tail}.

The event \(D_S>t\) starts at \(h=z_k^+\), and \(D_S\ge t\)
starts at \(h=z_k^0\), where
\[
 z_k=\frac{T-D_S-(D+1)\ell}{D},\qquad
 z_k^+=\lfloor z_k\rfloor+1,\qquad z_k^0=\lceil z_k\rceil .
\]
Both starting points lie in the window. Each drops by at most two
as \(k\) increases by one, so \eqref{layer:scale} and
\eqref{layer:tail} make both corresponding tail sums increasing
in \(k\).

The difference between these sums comes from the residue of \(k\)
modulo \(D\). Under uniform residues, the means of \(z_k^+-z_k\)
and \(z_k^0-z_k\) are \(1/2+1/(2D)\) and \(1/2-1/(2D)\).
For any \([0,1]\)-valued function of the residue, the actual expectation
differs from the uniform one by at most \(D\exp(-2N_1/D^2)\).
Apply \technique{Fourier inversion} on the residues. Each normalized
coefficient has magnitude at most one, and each nonconstant
character has expectation of magnitude
at most \(\cos(\pi/D)^{N_1}\le\exp(-2N_1/D^2)\).
Since \(\E\ell=0\), the terms in \(D_S\) cancel in
\eqref{layer:tail} and
\begin{equation}\label{layer:sign}
 \E_k\mathcal T_k(z_k^+)>\frac{\pi_0\sigma}{4D},
 \qquad
 \E_k\mathcal T_k(z_k^0)<-\frac{\pi_0\sigma}{4D}.
\end{equation}

\proofstep{From columns to sets of reports}
We need the first sign on every increasing subset of \(D_S>t\)
and the second on every relatively decreasing subset of \(D_S\ge t\),
in the coordinatewise order of the counts. We may replace
\(\Gamma\) by \(\Gamma-\tau\) in the first test and by
\(\Gamma+\tau\) in the second. Each normalized tail changes by at
most \(1/(8D)\), so monotonicity of the two sums and the signs in
\eqref{layer:sign} persist.

We use one height \(h_*=\lceil10cA\rceil\) above both starting
points where every column has positive tail sum. Indeed,
\(h_*\le100N^6 A\), so the same ratio estimates up to \(h_*\)
give \(P_h\ge\pi_0/2\) and \(\Gamma(h,k)+\tau\le-\sigma/2\)
for \(0\le h\le h_*\). Increasing the starting point from zero
to \(h_*\) adds at least \(h_*\pi_0\sigma/4\), more than the
possible deficit at zero by \eqref{layer:tail}. Every higher tail
is nonnegative as well, since the coefficient increases in \(h\).

For an increasing set, the columns containing \(h_*\) form a final
segment. In each such column the selected tail has at least the
sum starting at \(z_k^+\), since all removed terms are negative.
The average of these starting sums over a final segment is at
least their full average. The other columns contribute nonnegative
tails. For a relatively decreasing set the columns containing
\(h_*\) form an initial segment. Their selected prefixes have sum
at most the sum starting at \(z_k^0\), since each omitted tail
is nonnegative. All other columns contain only negative terms.
The initial segment average is at most the full average.

To apply these two signs, let \(V=D_S-t-u\). The single-item
upper bounds in \eqref{eq:binary} make \(V\) increasing in the
counts. Participation gives \(V\le D_S-t\). On \(D_S>t\) we have
\((u^*-u)_+=V_+\), whose positive level sets are increasing.
On \(D_S\ge t\) the positive level sets of
\((u-u^*)_+=(-V)_+\) are relatively decreasing.
Below the threshold \(u^*=0\) and \(\Gamma<-\tau\).
The \technique{layer-cake formula} now gives
\(\E[\Gamma(u^*-u)]\ge\tau\E|u-u^*|\), proving \eqref{layer:loss}.

\subsection{One More Item and the Objective at the Threshold}

We now add an item with difference \(H\), high probability
\(\omega/(1+\omega)\), and low value \(\omega B H\), where
\(B=\sigma+\kappa\lambda>0\). We choose the odds \(\omega>0\)
below. Write \(u,U\) for the buyer's utilities when this item is
low and high, respectively. In the low case \(F_{\rm base}\) still counts
only the original and group items and subtracts \(u\). In the high
case let \(y\) denote the original low allocations in difference
units. Conditional on the two counts, put
\[
 F_t(U,y)=\E_S\left[
   \sum_{i\notin S}w_i y_i(S)
       +\{\lambda+c(T-t)\}U(S)\right].
\]
In particular \(F_T=\mathcal V\). Let \(R_{\rm high}\) be the
contribution of all high items in \eqref{eq:revenue}, including the
new one. For a mechanism earning \(R'\), we have
\begin{equation}\label{layer:auction}
 (1+\omega)(R'-R_{\rm high})
 \le F_{\rm base}+\omega\bigl(\kappa\E_{j,k}F_t(U,y)-B\E u\bigr).
\end{equation}
Indeed, the new item's low allocation in difference units is at
most \(U-u\). When it is high we replace only the group items'
low allocations by their single-item bounds. The coefficient of
\(U\) becomes
\(-\sigma+2qh+2q(1+1/D)\ell+B=\kappa\{\lambda+c(T-t)\}\).

\proofstep{Attaining the lower bound}
For each threshold put
\[
 L_t(S)=(D_S-t+H)_+,\qquad C_t(S)=H+(D_S-t)_+ .
\]
We take \(u=u^*\) with the allocations in \eqref{layer:loss}.
When the new item is high we choose an optimizer for \(\Phi\)
at \(t=T\). At lower thresholds we take \(U=C_t\) and at higher
thresholds \(U=L_t\), with original low allocations equal to
single-item increments. Write \(\widehat F_t\) for these values
of \(F_t\), so \(\widehat F_T=\Phi\). We also use single-item
increments for the low group items and \(U-u^*\) for the new
item when low. This makes \eqref{layer:auction} tight.

We check joint deviations because the choice at \(T\) can be any
optimizer. At fixed counts, the original constraints hold by
\eqref{eq:binary} at \(T\) and by increasing increments elsewhere.
Write \(A_1=W+H+T\). For \(t\ge A_1\) the high utility is zero.
For \(t\le0\) it equals \(D_S-t+H\). A group item of difference
\(d\in\{D,D+1\}\) moves the threshold from \(t\) to \(t-d\).
Since \(d>A_1\), at most one endpoint lies in \((0,A_1)\).
If the start lies there, \(L_t\le U\le C_t\) bounds the increment
between zero and \(d\). It increases weakly with \(S\) by the
original single-item upper bounds. If the end lies there, the
increment equals the ending utility, which is increasing in \(S\)
and at most \(W+H\). The two outer formulas give the same bounds
when neither endpoint is in the middle.

The increment also increases weakly when we add another group item.
To see this, compare the sum of utilities at the start and after
both additions with the sum at the two one-item endpoints.
If either endpoint is in the middle, the starting utility is zero.
The endpoints differ by at most one in threshold, so each utility
there is at most \(W+H+1\). After both additions it is at least
\(D-A_1>2(W+H+1)\). Otherwise, if one endpoint is in the zero
region, monotonicity suffices. If both are in the linear region,
the second increment is the full difference.
For a joint deviation we can therefore add the original items
first and then the group items. Each group increment covers its
allocation at the starting report.

The difference \(U-u^*\) lies in \([0,H]\) and is nondecreasing
under additions. At \(t=T\) the bounds coincide when \(D_S\ge T\),
and below \(T\) the base utility vanishes. At other thresholds the
claim follows from the two formulas for \(U\). A group addition
either starts with difference zero or ends with difference \(H\).
Thus a deviation that also hides the new item is covered by adding
it last. All utilities are nonnegative.

\subsection{Bounding the Gain Away from the Threshold}

In an arbitrary mechanism the upper bound on \(U\) comes from
\(U\le H+u\). A shortfall below \(L_t\) requires a different
argument. We show that any such gain at a higher threshold costs
more at a lower one.

For \(t\ne T\), substituting the original single-item bounds
into \(F_t\) gives
\[
 F_t(U,y)\le \E_S[\alpha_t(S)U(S)],\qquad
 \alpha_t(S)=\lambda+c(T-t)+D_S-\mu .
\]
Equality holds for the reference choice. By \eqref{layer:scale}
and integrality of \(t\), the coefficient is positive for \(t<T\)
and negative for \(t>T\). Set
\[
 G=1+|\lambda|+W+c\{DN_0+(D+1)N_1\},\qquad e=\E|u-u^*|.
\]
For \(t<T\), excess over \(C_t\) increases the upper bound by at
most \(Ge\) in total, since \((U-C_t)_+\le(u-u^*)_+\).
Each shortfall below \(C_t\) subtracts \(\alpha_t(S)\) per unit.
For \(t>T\), a gain requires \(U<L_t\), possible only for
\(t<W+H\).

Pair each such column entry \((j,k)\) with \((j+1,k)\), whose
threshold \(t'=t-D\) is negative. If \(U'\) is its utility, the
single-item bound \(U'\le U+D\) and participation give
\[
 (L_t-U)_+\le(C_{t'}-U')_+ .
\]
This \technique{pairing of adjacent counts} is injective. In this range \(|j-j_0|\le2N_1+2D\)
by \eqref{layer:t}, so the new entry has relative probability
\((N_0-j)/(j+1)>1/2\). Its coefficient more than pays for the
possible gain since
\[
 \tfrac12\alpha_{t'}(S)
 \ \ge\ \tfrac12\{c(D-W-H)-|\lambda|-W\}
 \ >\ c(W+H)+|\lambda|+W\ \ge\ |\alpha_t(S)|.
\]

\proofstep{The affine comparison}
Let \((\bar U,\bar y)\) be the conditional average at \(t=T\)
when the new item is high. The counts are independent of \(S\),
so \eqref{eq:binary} holds for this average. Summing the paired
bounds gives
\[
 \E_{j,k} F_t(U,y)\le
    \sum_{t\ne T}\rho_t\widehat F_t
       +\rho_T\mathcal V(\bar U,\bar y)+Ge .
\]
We now specify the two affine constants in \eqref{layer:interval}.
They remove exactly the revenue terms common to the two comparisons.
Take
\begin{align*}
 a&=\frac{\omega\kappa\rho_T}{1+\omega},\\
 b&=R_{\rm high}+\frac{1}{1+\omega}
  \left[F_{\rm base}^*+\omega\left(
    \kappa\sum_{t\ne T}\rho_t\widehat F_t-B\E u^*\right)\right].
\end{align*}
The reference mechanism earns \(b+a\Phi\).
By \eqref{layer:loss} and \eqref{layer:auction}, any optimal
mechanism satisfies
\begin{equation}\label{layer:optimal}
 \omega\kappa\rho_T\Phi\le (1+\omega)(R-b)
 \le\omega\kappa\rho_T\mathcal V(\bar U,\bar y)
       -\{\tau-\omega(B+\kappa G)\}e .
\end{equation}

\proofstep{Choosing the odds}
The upper violation of the average at \(T\) satisfies
\(\E_S(\bar U-C)_+\le e/\rho_T\).
To make this at most \(\eta\), put \(\Lambda=1+W+T+|\lambda|\).
The allocation term in \eqref{eq:objective} is at most \(W^2\)
and \(C\le H+W\). Thus
\[
 \mathcal V(\bar U,\bar y)-\Phi
       \le 2\Lambda^2+|\lambda|e/\rho_T .
\]
We take
\[
 \omega=\frac{\tau\eta}
 {2(B+\kappa G+\kappa|\lambda|+2\kappa\Lambda^2)} .
\]
Then \eqref{layer:optimal} gives
\(\tau e/2\le2\omega\kappa\rho_T\Lambda^2\), so \(e\le\eta\rho_T\).
The conditional average qualifies for \(\Phi_\eta\). Dropping
the nonpositive error term in \eqref{layer:optimal} proves
\eqref{layer:interval}.

\proofstep{Computing the constants}
We compute the distribution of \(D_S\) by \technique{discrete convolution}
of the original two-point laws on the integers from zero to \(W\).
Both \(F_{\rm base}^*=\E[\Gamma u^*]\) and each
\(\widehat F_t\) for \(t\ne T\) use only this sum and the two
binomial counts, since the single-item bounds hold with equality.
We can compute \(r\) by scanning the binomial probabilities, whose
denominator is \(2^{N_0}\). The joint probabilities have a common
denominator given by the product of all marginal denominators.
All these computations use polynomially many bits and operations.
The count estimates and \eqref{layer:scale} give polynomial bounds
on the sum of the high values and on the reciprocals of
\(\tau,\kappa,\rho_T,\omega\). In particular,
\[
  \frac1a=\frac{1+1/\omega}{\kappa\rho_T}
          \le \frac{(1+1/\omega)(N_1+1)}{\kappa\pi_0} .
  \qedhere
\]
\end{proof}

%% file: auxiliary.tex
\section{Isolating Inequalities with Auxiliary Items}\label{sec:auxiliary}

We want to impose an inequality on five allocation probabilities by
letting the buyer hide the five items together with a sixth. We choose
the value difference of the sixth item to bring the sum close to \(T\).
The seller could relax the inequality by delivering that item less often.
To make this costly, we include it in other sets whose value differences sum
exactly to the amount \(T-D_r\) still available at a pure report \(r\).
The weights of the items must work for every \(r\), even though this
amount varies.

\subsection{Which Inequalities Can Be Imposed?}

The small items have positive integer value differences with sum \(W_{\rm s}\).
We specify a list of \emph{gate items}, whose deviations
\(z_j=y_j(r)-\theta_r d_j\) from
proportional allocation will enter the inequalities. For each gate type
\(j\) we prescribe a positive rational total weight \(v_j\). An instruction
\((E,q)\) specifies a multiset \(E\) of five gate types and an integer
offset \(q\). Each occurrence of a type uses a distinct copy. We give
each instruction a \emph{filler}, an item with value difference
\[
 d_{f(E,q)}=T-q-\sum_{j\in E}d_j .
\]
More generally, let \(I\) be a set of small items reported low and put
\(e=D_r+D_I-q\). By \eqref{eq:offset}, the inequality for adding the
five gate items, their filler and \(I\) is
\begin{equation}\label{aux:instruction}
 \sum_{j\in E}z_j
 \le (1-\theta_r)e_+ +\theta_r(-e)_+
       -z_{f(E,q)}+\sum_{i\in I}(\theta_r d_i-y_i(r)).
\end{equation}
When the upper bound has error, we may add \(\epsilon_r\) on the right
for \(|I|\le 1\). These comparisons use at most seven new items. For
the exact bound we allow every \(I\).

The fillers and the other items used to control them form the set
\(\mathcal A\) of auxiliary items. Together with the gate items they
are the large items. We give each large type eight copies. In a sum
over items \(w_j\) denotes one copy's weight. In an instruction \(z_j\)
denotes the common deviation of the copies of type \(j\) at a pure
report. We use the symmetry of the copies only for this equality.

The next lemma separates the prescribed inequalities from all other
choices of gate items. It also bounds the cost of changing any filler
allocation. The polynomial in this bound must be independent of the
scale \(\beta\) of the auxiliary weights.

\begin{lemma}\label{lem:auxiliary}
Given the small items, gate types, weights and instructions, we can
choose an integer \(B_0\) polynomial in their number, \(W_{\rm s}\),
the largest absolute offset, the weights \(v_j\) and their reciprocals.
We may increase \(B_0\) arbitrarily. Take \(\beta\) to be any fixed
positive power of \(B_0\) with integer exponent. Let \(M=2^\ell-1\),
where \(\ell\) is a multiple of four and \(\ell/\log B_0\) is a
sufficiently large fixed constant up to rounding. For all sufficiently
large \(B_0\) we can construct independent large items with integer
value differences in \([3M,25M]\) and the prescribed gate weights,
with the following properties.

\begin{enumerate}
\item If a set containing a gate item has total value difference
within \(1000(1+W_{\rm s})\) of \(T\), its large items consist of
exactly one prescribed multiset and its filler. Each small item
reported low at \(r\) can be combined with six auxiliary items to
give total value difference \(T-D_r\).
\item The auxiliary weights satisfy
\(\sum_{j\in\mathcal A} w_jd_j=\beta T\) and
\(\sum_{j\in\mathcal A}w_j\le7\beta\).
For every pure \(r\) there is a nonnegative weighted sum \(\mathcal L_r\) of
slacks of \eqref{eq:offset}, each relaxed by \(\epsilon_r\), using
only sets of at most seven auxiliary items of total value difference \(T-D_r\).
For a fixed polynomial \(\mathcal P\) independent of \(\beta\),
{\boldmath
\begin{equation}\label{aux:stability}
 \begin{aligned}
 \sum_{j\in\mathcal A} w_jz_j
   &=-\beta \mathcal L_r+\frac{\beta T}{T-D_r}\epsilon_r,\\
 \max_{j\in\mathcal A}|z_j|
   &\le \mathcal P(B_0,\log M)(\mathcal L_r+\epsilon_r).
 \end{aligned}
\end{equation}}
\end{enumerate}
The construction takes time polynomial in \(B_0,\ell\) and the input
bit length. Every large item has high value with probability at least
an inverse polynomial in \(B_0,M\) and at most \(1/2\).
\end{lemma}

For the reference allocation we will set all auxiliary deviations to
zero. Suppose also that \(1/4\le \theta_r\le3/4\), each low small item has
\(z_i\le0\), and every gate deviation has absolute value at most
\(1+W_{\rm s}\). To check \eqref{eq:offset} it then suffices to check
\eqref{aux:instruction} for every instruction and every \(I\).
Indeed, with at most forty large items the left side is at most
\(40(1+W_{\rm s})\), whereas outside the prescribed range the right
side is at least \(250(1+W_{\rm s})\). Sets without gates have
nonpositive left side. Any forty large items already sum to at least
\(T\), so adding further items preserves the inequality by \(y_j\le d_j\).

\subsection{Balancing Six Integer Offsets}

To prove Lemma~\ref{lem:auxiliary} we will use items with value differences
near \(20M\). Six of them can reach the threshold. We first show how
much we can change the frequencies of their offsets while keeping
their sum fixed.

\begin{lemma}\label{aux:balance}
Let \(b\) tend to infinity through the integers and let \(t\) be an
integer with \(|t|=o(b)\). Write \(\mathcal H_t\) for the ordered
six-tuples in \(\{-b,\ldots,b\}^6\) with sum \(t\), and \(\pi_t\)
for the first marginal of the uniform law on \(\mathcal H_t\).
If a probability vector \(\pi\) on these integers has mean \(t/6\)
and \(\|\pi-\pi_0\|_\infty=o(1/b)\), then for all sufficiently large
\(b\) it is the common marginal of an exchangeable law on
\(\mathcal H_t\) giving each tuple mass at least \(1/(2|\mathcal H_t|)\).
\end{lemma}

\begin{proof}
\proofstep{The marginal map}
Let \(J_1,\ldots,J_6\) have the uniform law on \(\mathcal H_t\) and
write \(K_t h(j)=\E[h(J_2)\mid J_1=j]\).
For \(a=4,5,6\) let \(N_a(s)\) count ordered \(a\)-tuples in the
same interval with sum \(s\). We have \(N_a(s)=O(b^{a-1})\), with
a matching lower bound for \(|s|\le 3b/2\) by placing the first
\(a-1\) coordinates in a short interval of length proportional to
\(b\) around \(s/a\). Changing \(s\) by one costs \(O(b^{a-2})\)
tuples at the two endpoints of the last coordinate. Applying these
bounds to
\[
 \pi_t(j)=\frac{N_5(t-j)}{N_6(t)},\qquad
 K_t(j,k)=\frac{N_4(t-j-k)}{N_5(t-j)}
\]
gives \(\pi_t(j)\asymp b^{-1}\),
\(\|\pi_t-\pi_0\|_\infty=O(|t|/b^2)\), and adjacent differences of
\(K_t h\) bounded by \(O(\|h\|_\infty/b)\).

By exchangeability \(I+5K_t\) is self-adjoint in \(L^2(\pi_t)\) and
\[
 \langle h,(I+5K_t)h\rangle_{\pi_t}
 =\frac16\,\E\left[\left(\sum_{i=1}^6 h(J_i)\right)^2\right] .
\]
Its kernel is spanned by \(j-t/6\). Indeed, if the sum vanishes
on every tuple, replacing \(j,k\) by \(j+1,k-1\) shows that all
first differences agree. The four other coordinates can supply any
required sum since \(|t-j-k|\le 2b+|t|<4b\).

\proofstep{Uniform inverse bound}
If the inverse on the orthogonal complement were unbounded in sup
norm, we could take a sequence of functions \(h\) in that complement
with \(\|h\|_\infty=1\) and \(\|(I+5K_t)h\|_\infty\to0\).
Interpolate linearly at the points \(j/b\). The interpolants of
\(-5K_t h\) are uniformly bounded and uniformly Lipschitz. By the
\technique{Arzel\`a--Ascoli theorem} a subsequence of the
interpolants of \(h\) converges uniformly to a
continuous function \(\varphi\) of norm one.

The first five rescaled coordinates converge in law to the uniform
distribution on \(\{x\in[-1,1]^5\mid|\sum_i x_i|\le1\}\). This follows
from \technique{Riemann sums} since the boundary has measure zero and \(t/b\to0\).
The sixth coordinate converges jointly to the negative sum of the
first five. The quadratic form therefore gives
\(\sum_i \varphi(x_i)=0\) on every zero-sum six-tuple in \([-1,1]^6\),
by continuity and full support. Tuples with at most three nonzero
entries show that \(\varphi\) is odd and additive on the interval.
Continuity makes it linear. Orthogonality in the limit gives
\(\E[X_1\varphi(X_1)]=0\) for the limiting first coordinate \(X_1\).
Its variance is positive, contradicting \(\|\varphi\|_\infty=1\).

\proofstep{Changing the law}
The mean condition makes \(\pi/\pi_t-1\) orthogonal to \(j-t/6\),
and the counting bounds give it sup norm \(o(1)\). We can thus solve
\((I+5K_t)h=\pi/\pi_t-1\) with \(\|h\|_\infty=o(1)\).
Multiply the uniform mass by \(1+\sum_i h(J_i)\). This factor is
at least \(1/2\) for large \(b\). Its conditional mean given
\(J_1=j\) is \(\pi(j)/\pi_t(j)\).
\end{proof}

\subsection{Choosing the Value Differences and Weights}

\begin{proof}[Proof of Lemma~\ref{lem:auxiliary}]
The choices of offsets must do two jobs. Their sums distinguish
the instructions, and their inclusion probabilities determine the
objective weights of the auxiliary items.

\proofstep{Gate types and fillers}
Number the gate types from \(1\) to \(v\). Let \(Q_*\) bound the
absolute offsets and put \(J_*=1000(1+W_{\rm s})\). To separate
distinct multisets even after adding small items, choose an integer
\(s_*>2(J_*+Q_*+W_{\rm s})\). In base \(b_*=5v^5+1\) encode five
powers of each index by
\[
 A_j=s_*\sum_{i=1}^5 b_*^{i-1}j^i,\qquad
 d_j=116M/5+A_j .
\]
Since \(5\mid M\), the value differences are integral. The sum of five
codes, divided by \(s_*\), gives the five power sums without carries.
\technique{Newton's identities} recover the multiset, so distinct sums differ by
at least \(s_*\). The filler value difference is
\(4M-(q+\sum_{j\in E}A_j)\), strictly below \(4M\).
We take \(s_*\) minimal and \(B_0\) at least the number of types and
instructions, \(J_*+W_{\rm s}+Q_*\), all \(v_j,1/v_j\), and
\(5\max_j A_j+Q_*\). These choices precede the choice of \(M\).

\proofstep{Auxiliary items}
Put \(R_{\rm aux}=B_0^6\). We include a central type of value difference
\(20M+j\) for each integer \(|j|\le R_{\rm aux}\). In particular, six
central offsets can sum to \(-D_r-d_i\) for any small item \(i\)
reported low. The other types besides the fillers come in pairs
with value differences \(20M\pm x\). We denote them by \(+x,-x\), retaining
separate labels if their value differences coincide with central ones.
We use only the following positive \(x\), merging repetitions.

The endpoint is \(d_*=4M\). Starting with each filler value difference,
repeatedly double modulo \(d_*\), keeping all nonzero offsets until
zero or the first repetition. After two steps the residues are
multiples of four and \(2^\ell\equiv1\pmod M\), so each such list has
length at most \(\ell+2\). We also include the chain
\(x_1<\cdots<x_{h_*}=d_*\) obtained by repeated halving and rounding down,
read in reverse order, stopping just before the first result at most
\(R_{\rm aux}\). Thus
\[
 R_{\rm aux}<x_1\le 2R_{\rm aux}+1,\qquad
 x_{i+1}-2x_i\in\{0,1\},\qquad
 2^{h_*}=O(M/R_{\rm aux}).
\]

\proofstep{Separation}
All large value differences lie in \([3M,25M]\), so a set within \(J_*\)
of \(T\) contains at most forty large items. Six gates already exceed
this range. Five gates leave room for exactly one filler to reach it,
since their sum is \(116M+O(B_0)\) and the other auxiliary types have
value differences at least \(16M\). The separation \(s_*\) forces the
filler's multiset to be exactly the five types present.

Suppose instead there are \(a\) gates with \(1\le a\le4\).
Modulo \(M\), their value differences contribute \(aM/5\) plus small
integers. Every other contribution is a sum of a bounded number of
terms \(c\,2^i\) with \(|c|\le 2B_0^6\). Indeed, the doubling lists
shift the small integer part of each filler, while
\(\lfloor4M/2^i\rfloor=2^{\ell+2-i}-1\) for \(2\le i\le\ell+2\).
The first two chain values taken from the endpoint are multiples of
\(M\). We may include the small items' total and the distance from
\(T\) as two more small integers. A sum in range would thus imply
\[
 aM/5+\sum_{j=1}^k c_j2^{i_j}\equiv0\pmod M,\qquad k\le100 .
\]
Multiplying by \(2^u\) rotates the exponents modulo \(\ell\).
We can keep every rotated exponent out of the last
\(\lceil\log_2(10^4 B_0^6)\rceil\) positions, since each exponent
rules out only that many shifts and we choose \(\ell/\log B_0\)
sufficiently large. The rotated sum of small terms then has absolute
value less than \(M/10\), while \(2^u aM/5\) is at distance at least
\(M/5\) from every multiple of \(M\).

\proofstep{Sets of prescribed sum}
We now construct sets of auxiliary items of total value difference \(T-D_r\).
The table lists the noncentral items and the number of free central
positions. In the filler row \(f\) denotes a filler item. In the
doubling row \(x\) runs over the nonzero residues on the filler lists,
\(v'=2x\bmod d_*\) and \(b'=2x-v'\in\{0,d_*\}\). Whenever \(v'\)
or \(b'\) is zero we replace that entry by one more free central
position.
\[
\begin{array}{lll}\toprule
 \text{Choice} &\text{Noncentral items}&\text{Central positions}\\ \midrule
 \text{Central only}&\varnothing&6\\
 A(x) & +x,-x &4\\
 F & \text{five copies of }-d_* &2\\
 \text{Filler } f & f,-d_f &5\\
 \text{Doubling at }x & +x,+x,-v',-b' &2\text{ before replacements}\\
 B(0)&-x_1&5\\
 B(i),\ 1\le i<h_* & +x_i,+x_i,-x_{i+1}&3\\ \bottomrule
\end{array}
\]
Here \(A(x)\) is available for every pair. We initially fill the
central positions uniformly over ordered tuples with the required sum
of offsets. That sum is \(-D_r\) or \(1-D_r\), except in \(B(0)\)
where it is \(x_1-D_r\). Each central type then has expected count
\(O(1/R_{\rm aux})\) in any choice. For two positions this follows by
counting pairs. With more positions we use the counting argument of
Lemma~\ref{aux:balance}. Even for \(B(0)\) we can place the first four
offsets within a small fixed fraction of \(R_{\rm aux}\) of
\((x_1-D_r)/5\) and still complete the tuple.

\proofstep{Fixed weights}
At \(D_r=0\), give each choice involving noncentral items mass
\(B_0^{-2}\) and put the rest on the central-only choice. The former
choices number \(O(B_0\ell)\), so their total mass is \(o(1)\).
Use distinct copies uniformly without replacement within each type.
For each auxiliary copy \(j\) set \(w_j\) equal to \(\beta\) times
its inclusion probability. Every set sums to \(T\) and uses at most
seven items, giving both aggregate weight bounds in the lemma.
For each gate copy set \(w_j\) equal to one eighth of its type's
prescribed weight. We realize all weights by \(p_j=w_j/d_j\).
The counts take polynomial time by enumeration in at most six
central positions. All probabilities are rational and at least an
inverse polynomial since each type occurs in a choice of positive
mass and the dimension is fixed. Taking \(M\) sufficiently large
relative to \(\beta\) and \(B_0\) ensures \(p_j\le1/2\).

\proofstep{Adapting the masses to \(r\)}
We need the same inclusion weights \(w_j/\beta\) at sum \(T-D_r\).
The total mass must now be \(l_r=T/(T-D_r)=1+O(B_0/M)\), by summing the
weighted value differences. Each choice has six items except \(F\)
and the filler choices, which have seven. We change the mass of \(F\)
by \(\delta=6(1-l_r)\) and keep the filler masses fixed. At total
mass \(l_r\) this preserves the total count of items.

To restore each noncentral count, view a choice as its vector of
noncentral counts and let \(\mathbf e_x\) denote the coordinate for
type \(+x\). The table gives
\[
 \begin{aligned}
 F-5A(x_{h_*})&=-5\mathbf e_{x_{h_*}},\\
 B(i)-A(x_{i+1})&=2\mathbf e_{x_i}-\mathbf e_{x_{i+1}}
                       &&(1\le i<h_*),\\
 B(0)-A(x_1)&=-\mathbf e_{x_1}.
 \end{aligned}
\]
We first change the mass of \(A(x_{h_*})\) by \(-5\delta\). We cancel
the resulting change in \(+x_{h_*}\) using the second difference at
\(i=h_*-1\), and proceed down the chain, ending with the last
difference. The total absolute change is
\[
 O(2^{h_*}|\delta|)=O(B_0/R_{\rm aux})=o(B_0^{-2}).
\]
Each noncentral choice retains at least half its original mass.

Give the remaining mass to the central-only choice. The outstanding
central counts sum to six times this mass. Their value differences
sum, with these counts, to \(T-D_r\) times this mass because
\(l_r (T-D_r)=T\). Dividing the outstanding counts by six times the
remaining mass therefore gives mean offset \(-D_r/6\).
Each entry of this vector differs from \(\pi_0\) of
Lemma~\ref{aux:balance} by \(o(1/R_{\rm aux})\), since the
noncentral choices have total mass \(o(1)\) both before and after the
change and each contributes \(O(1/R_{\rm aux})\) per unit mass at
each offset. In particular the vector is positive.
Lemma~\ref{aux:balance} with \(b=R_{\rm aux}\) and \(t=-D_r\)
realizes it and keeps positive mass on every admissible tuple.
Only the weights at \(D_r=0\) enter the input.

\proofstep{The loss in the objective}
Write \(\mu_r(A)\) for the resulting mass of an auxiliary set \(A\).
For each such set the relaxed inequality is
\(\sum_{j\in A}z_j\le\epsilon_r\). Define
\[
 \mathcal L_r=\sum_A\mu_r(A)\left(\epsilon_r-\sum_{j\in A}z_j\right).
\]
The masses sum to \(T/(T-D_r)\) and the inclusion weights are
\(w_j/\beta\), proving the first identity of \eqref{aux:stability}.
Each selected tuple and choice of copies has mass at least the
reciprocal of a fixed polynomial in \(B_0,\ell\). This follows from
the two half-mass bounds, the fixed tuple sizes, and eight copies per
type. Thus the absolute sum of deviations on every selected set is
bounded by a fixed polynomial in \(B_0,\ell\) times
\(\mathcal L_r+\epsilon_r\).

\proofstep{From sums to individual deviations}
We use \(\mathcal E\) for this last bound, allowing fixed polynomial
factors in \(B_0,\ell\). We track factors of \(M\) explicitly.
Exchanging two central offsets as in Lemma~\ref{aux:balance} shows
that any two first differences of central deviations differ by
\(O(\mathcal E)\). Summing over at most \(2R_{\rm aux}\) steps
gives central deviations \(a+bj+O(\mathcal E)\) and
\(6a-bD_r=O(\mathcal E)\).

Write the deviations of the paired types as \(a+\tau_{+x}\) and
\(a+\tau_{-x}\). The choices \(A(x)\) and \(F\) give
\[
 \tau_{+x}+\tau_{-x}=O(\mathcal E),\qquad
 5\tau_{+d_*}=a+O(\mathcal E).
\]
The five central positions of \(B(0)\) give
\(\tau_{+x_1}=b x_1+O(\mathcal E)\). For \(1\le i<h_*\), the sum of
central offsets in \(B(i)\) is \(x_{i+1}-2x_i-D_r\), so
\[
 \tau_{+x_{i+1}}-b x_{i+1}
    =2(\tau_{+x_i}-b x_i)+O(\mathcal E).
\]
Propagating to the endpoint costs a factor of order
\(M/R_{\rm aux}\). We use this estimate only to bound the slope.
Since \(5d_*=20M\),
\[
 \left|(20M-D_r/6)b\right|
   =O\bigl((M/R_{\rm aux})\mathcal E\bigr),\qquad
 |b|=O(\mathcal E/R_{\rm aux}).
\]
It follows that \(a\), all central deviations and \(\tau_{+d_*}\) are
\(O(\mathcal E)\). Solving the chain recurrence backwards now divides
the error by two at each step, so all paired deviations on the chain
are \(O(\mathcal E)\).

The doubling choices give
\(2\tau_{+x}=\tau_{+v'}+O(\mathcal E)\), taking the term at zero to be
zero, since \(b'\) is zero or the endpoint. Taking the largest
absolute value over the finite lists bounds every such deviation by
\(O(\mathcal E)\), including on cycles. Each filler occurs with
type \(-d_f\) and five central items. Its deviation is at most
the sum of their absolute deviations plus \(O(\mathcal E)\) in
magnitude. This gives \eqref{aux:stability}.
\end{proof}

%% file: program.tex
\section{Computing the Allocation of the Marker Item}\label{sec:program}

In state \(10\) the target allocation of \(Y\) depends on which ordinary
items the buyer reports high. We use a deviation to read each bit of
this report. If the buyer reports item \(i\) low, she can hide a high
value of \(i\) together with the high values of a particular set of
large items. If she reports \(i\) high, this deviation is unavailable.
The difficulty is that the seller can also weaken the constraint by
delivering \(i\) less often. We choose the weights of the large items
so that doing so costs more than the seller can gain from changing the
result of the computation.

\begin{proof}[Proof of Theorem~\ref{thm:program}]
For \(i\in\mathcal I_r\), write \(\bar y_i(r)=d_i/2-\sigma_i\).
Thus \(\sigma_i=2td_i\) for an ordinary item and
\(\sigma_Y=cF(S)\). We use \(z_j\) for the common deviation of the
copies of gate type \(j\) after averaging.

\textit{Instructions.}
The construction uses exact matches \(e=D_r+D_I-q=0\) for all
operations except the constant one. We allow a common error
\(\xi_r=\epsilon_r+\max_{j\in\mathcal A}|z_j|\) to account for the
upper bound and the choice of filler. For a match with \(|I|\le1\),
equation~\eqref{aux:instruction} gives
\begin{equation}\label{prog:raw}
 \sum_{j\in E}z_j\le\xi_r+\sum_{i\in I}(\theta_r d_i-y_i(r)).
\end{equation}
The multiplicities on the left follow by averaging over distinct
copies of each repeated type. For the target we check
\eqref{aux:instruction} with zero error for every \(I\).

We describe the gates by their unscaled values, suppressing the argument
\(r\). We set each new value to the smallest prescribed upper bound
at slope \(1/2\) with the target small allocations and zero error.
At the actual target slope we multiply these values by \(\nu_r\).
We fill vacant positions with a gate \(o\) of value zero.
Let \(\mathcal L=\{0,100,\ldots,W\}\) and set
\[
 \mathcal D=\bigcup_{x,y\in\{0,1\}}(xd_X+yd_Y+\mathcal L).
\]
An instruction with no specified offset uses every \(q\in\mathcal D\).
Taking \(q=D_r\) and \(I=\varnothing\) bounds the sum of its values
by zero. Five copies of \(o\) give the zero gate itself.
For a gate of value one we use five copies and the offsets
\(\mathcal D-10\). Taking \(q=D_r-10\) gives an upper bound
\(10(1-\theta_r)/5=\nu_r\) on its actual deviation.
Every other possible \(e\) is also \(10\) modulo \(100\), so the
smallest negative magnitude is \(90\). At the target
\(1/2\le \theta_r\le3/4\) and \(y_i(r)\le d_i/2\) for every low small
item. Thus no choice of \(I\) tightens this bound.

All remaining offsets are multiples of \(100\). If \(e\ne0\), the
first two terms on the right of \eqref{aux:instruction} give at least \(25\)
at the target, whereas the five gates contribute at most five.
We need only check exact matches. For ordinary instructions the empty
match already gives the tightest bound since \(\theta_r d_i-y_i(r)\ge0\).
We denote a gate by its unscaled value in a list of instructions.
For an input \(v\) and a new output \(g\), the pair \((g,v)\)
gives \(g=-v\) and \((g,g,v)\) gives \(g=-v/2\).
Using earlier gates for the negatives of two inputs, we obtain their
sum or average with one or two copies of the output. With a gate of
value \(-1\), the two bounds \(g\le1-v\) and \(g\le1-v'\) give
the \technique{Boolean NOR} of \(v,v'\), which is one exactly when both inputs
are zero. We use fresh output types for these operations.

\textit{Identifying the report.}
To test \(D_r>\ell'\), we give a gate an upper bound of one and a
second instruction containing just that gate and the padding, with
offsets \(q\in\mathcal D\) satisfying \(q\le\ell'\).
When \(D_r\le\ell'\) the empty match forces a value of zero.
When \(D_r>\ell'\) adding small items only increases \(e\).
Taking the difference of the tests at \(d_X+\ell-100\)
and \(d_X+\ell\) gives a gate
\(I_\ell=\mathbf 1_{\{D_r=d_X+\ell\}}\) for each \(\ell\in\mathcal L\).
The separation of \(d_X,d_Y,W\) ensures that exactly one of these
gates is one in state \(10\), at \(\ell=D_S\). All of them vanish
in the other states.

For every ordinary \(i\) and every \(\ell\in\mathcal L\), we compute
\[
 C_{i\ell}=2td_i I_\ell-(1-I_\ell).
\]
We form the first term by reading the binary digits of \(2td_i\)
from right to left, starting at zero and averaging the current value
with \(I_\ell\) for a one and with zero for a zero.
We give a new gate \(R_{i\ell}\) an upper bound of one.
Two additional instructions share the offset \(d_X+\ell+d_i\).
Their lists before padding are
\[
 (C_{i\ell})\qquad\text{and}\qquad(C_{i\ell},R_{i\ell}).
\]
If \(I_\ell=0\), we take \(R_{i\ell}=1\). Both sums are nonpositive,
even if several small items together give an exact match.

Suppose \(I_\ell=1\). To match the offset we must add exactly \(i\).
Indeed, the ordinary value differences are distinct, two exceed any one, and
\(d_Y>W\). If \(i\) is high we may take \(R_{i\ell}=1\).
If \(i\) is low we take \(R_{i\ell}=0\). Both instructions then
meet their bounds since
\[
 \nu_r C_{i\ell}=\nu_r\sigma_i
 \le (\theta_r-1/2)d_i+\sigma_i=\theta_r d_i-\bar y_i(r).
\]
The AND over \(\ell\) of the \(R_{i\ell}\) therefore reads the high
bit of \(i\) in state \(10\) and gives one everywhere else.
The first instruction also limits how much the seller can deliver
when \(i\) is low.

\textit{Computing the output.}
We evaluate the given circuit on these bits, replacing each Boolean
operation by a constant number of two-input NOR gates. We obtain the
fractional part of the output by reading the digits from right to
left and averaging with zero or one as above. We then add the integer
bit, which can be one only when the fractional part is zero.
The output gate \(F_0\) now has value \(F(S)\) at \(10\) and
the value of \(F\) on the all-one input elsewhere. Including the
AND trees, the circuit from the \(R_{i\ell}\)'s to \(F_0\) has bounded
fan-out and logarithmic depth independently of \(h,d_X,p_X\).

We now apply \(v\mapsto-v/2\) to \(F_0\) successively \(h\) times.
Since \(h\) is odd, the last gate \(J_h\) has value \(-cF_0\).
For each \(\ell\) we form an output gate
\(O_\ell=-J_h-(1-I_\ell)\) and give \((O_\ell)\) the additional
offset \(d_X+d_Y+\ell\). For \(I_\ell=0\) its value is nonpositive.
For \(I_\ell=1\) the only exact match adds \(Y\) alone, since the
ordinary value differences sum to less than \(d_Y\). Its bound holds by
\[
 \nu_r O_\ell=\nu_r cF(S)\le \theta_r d_Y-\bar y_Y(r).
\]
All unscaled gate values lie in \([-1,1]\). Lemma~\ref{lem:auxiliary}
handles all combinations other than the specified instructions.
This also applies when the separate gate for \(X\) is present with
its own type and its prescribed instructions.

\textit{Departures from the target.}
Fix any pure report. We compare the actual deviations to
\(\nu_r Z_j(r)\), which uses the mechanism's own slope \(\theta_r\).
For a gate \(j\) let its signed error be
\(\eta_j=z_j-\nu_r Z_j(r)\). For a small item \(i\in\mathcal I_r\)
put \(\eta_i=y_i(r)-\theta_r d_i+\nu_r\sigma_i\).
At each gate we choose an instruction that attains its defining
minimum, using the empty match whenever it gives that minimum.
This comparison needs only \(\nu_r\ge0\), since \(u(r)\ge0\)
and \(D_r<H\) imply \(\theta_r<1\).

For an ordinary operation with output \(j\), we subtract the
target equality from \eqref{prog:raw} and divide by the number of
copies of \(j\). This gives
\begin{equation}\label{prog:charge}
 (\eta_j)_+\le\xi_r+\sum_i m_{ji}(\eta_i)_- .
\end{equation}
Here \(m_{ji}\) is the multiplicity of the earlier gate \(i\)
divided by that of \(j\), maximized over its possible defining
instructions. We include the padding in this count and treat the five
copies defining \(o\) as outputs. The unit gate satisfies
\(5\eta_j\le\xi_r\) by taking \(e=10\) in \eqref{aux:instruction}.
For a matched \(\ell\) in state
\(10\), the instructions that add one small item give
\[
\begin{aligned}
 (\eta_i)_+ &\le \xi_r+4(\eta_o)_-+(\eta_{C_{i\ell}})_- &&(i\notin S),\\
 (\eta_{R_{i\ell}})_+ &\le \xi_r+3(\eta_o)_-+(\eta_{C_{i\ell}})_-+(\eta_i)_-
                       &&(i\notin S),\\
 (\eta_Y)_+ &\le \xi_r+4(\eta_o)_-+(\eta_{O_\ell})_- .
\end{aligned}
\]
Every other \(R_{i\ell}\) uses its upper bound of one.
For each low \(i\) only one of these gates uses \((\eta_i)_-\).

\textit{Choosing the weights.}
We give each error its coefficient in the objective, \(v_j\) for a
gate and \(w_i\) for a small item. We choose the gate weights so
that the coefficient of any negative part on the right of the
weighted bounds is at most three quarters of its own weight.

We start with \(v_{O_\ell}=4w_Y\) for every \(\ell\) and
\(v_{J_h}=4\sum_\ell v_{O_\ell}\).
Along the \(h\) halvings we give the parent two thirds of the
child's weight. Since the error coefficient is \(1/2\), a child
can use at most three quarters of its parent's weight.
This leaves \(v_{F_0}=v_{J_h}(2/3)^h\).
From \(F_0\) back to the gates \(R_{i\ell}\) we give each parent
four times the sum of its children's weights times the corresponding
coefficients in \eqref{prog:charge}. We may include every input in
the circuit by taking the AND of an output bit with tautologies
of the form \(b\lor\neg b\) in a balanced tree. We discard unused
internal gates. Bounded fan-out and logarithmic depth bound each
weight in this part by a polynomial times \(v_{F_0}\).
We choose \(h\) odd and large enough that
\(v_{R_{i\ell}}\le w_i/4\) for every \(i,\ell\).
This takes only \(O(\log(N+W+d_Y+2))\) halvings because this part
of the circuit is independent of \(h\).

We assign the remaining weights in reverse order, using one plus
four times the total required by the children. For \(C_{i\ell}\)
this includes both \(w_i\) and \(v_{R_{i\ell}}\). We include all
padding in the weight of \(o\). The constants can have polynomial
fan-out. For the other gates we can repeat the threshold tests and
use balanced trees to make copies. The binary expansions of
\(2td_i\) now have \(O(h+\log W)\) digits. Hence the remaining
depth is logarithmic and all the weights and their reciprocals are
polynomially bounded. All gates and offsets can be listed before
choosing \(M\) and \(\beta\). The counts of offsets and gates
are independent of the magnitude of \(d_X\).

Let \(P^+\) and \(P^-\) be the weighted sums of the positive and
negative parts of the errors, and let \(V_r\) be the sum of their
weights. The preceding bounds give
\[
 P^+\le V_r\xi_r+\tfrac34 P^-,
 \qquad
 P^+-P^-\le 2V_r\xi_r-\tfrac18(P^++P^-).
\]
By \eqref{aux:stability}, \(\xi_r\) is at most a fixed polynomial
in \(B_0,\log M\) times \(\mathcal L_r+\epsilon_r\). Replacing the comparison
values in both sums by the unscaled targets costs at most a polynomial
times \(|\theta_r-1/2|\), since the gates have absolute value at most
one and the small value differences are at most \(W_{\rm s}\).
This gives \eqref{prog:bridge} by
\[
 |\theta_r-1/2|\le \frac{D_r/2+u(r)}{T-D_r}
 \le \frac{(1+W_{\rm s})(1+u(r))}{M}.\qedhere
\]
\end{proof}

%% file: extension.tex
\section{When Large Items Have High Values}\label{sec:extension}

A large item is rarely high, but its value difference is of order
\(M\). Reports with exactly one such item can therefore contribute
more than the revenue gap we seek. We compute their contribution
up to a small error by one linear program. The same optimum enters
both sides of the comparison.

Let \(\mathcal B\) be the set of large items, including all the
auxiliary items and gates. Recall that \(3M\le d_j\le25M\) for
\(j\in\mathcal B\). We use
\[
 K=1+|\lambda|+W_{\rm s}+\sum_{j\in\mathcal B}w_j
\]
to bound the coefficients in \eqref{eq:objective}. Throughout this
section \(M\ge10K\). Write \(P_{\rm low}\) for the probability
that all large items are low and \(\omega_j=p_j/(1-p_j)\) for
the odds that item \(j\) is high. Since \(p_j=w_j/d_j\),
\[
 P_{\rm low}\ge1-\sum_{j\in\mathcal B}p_j
    \ge1-\frac{K}{3M}\ge\frac12,
 \qquad
 \sum_{j\in\mathcal B}\omega_j\le\frac K M .
\]
Dividing by \(P_{\rm low}\) gives the set \(B\subseteq\mathcal B\)
of high large items weight \(\prod_{j\in B}\omega_j\).
Independence leaves the distribution of the small items unchanged.
Thus the pure reports contribute their conditional mean
\[
 V_0=\E_r\left[\lambda u(r)+\sum_{i\notin r}w_i y_i(r)\right]
\]
to the normalized objective. We measure how far each such report is
from utility \(D_r/2\) and half allocation of every large item by
\[
 E_r=\left|u(r)-D_r/2\right|
       +\max_{j\in\mathcal B}\left|y_j(r)-d_j/2\right|,
 \qquad E_*=\max_r E_r .
\]

For a report with only \(j\) high among the large items, let
\(h_j\) stand for utility and \(Y_{jk}\) for the allocation of
another large item \(k\), multiplied by \(d_k\). Omitting the small
items gives the following program, with \(j,k\in\mathcal B\)
and \(k\ne j\).
\begin{equation}\label{ext:lp}
\begin{aligned}
 J=\max_{h,Y}\quad&
    \sum_{j\in\mathcal B}\omega_j
      \left(\lambda h_j+\sum_{k\in\mathcal B\setminus\{j\}}w_kY_{jk}\right)\\
 \text{subject to}\quad&
    d_j/2\le h_j\le d_j,\qquad 0\le Y_{jk}\le d_k,\\
 & h_j+\sum_{k\in A}Y_{jk}\le H+(d_j+D_A-T)_+
    \quad(A\subseteq\mathcal B\setminus\{j\},\ |A|\le40),\\
 & h_k\ge h_j-d_j+Y_{jk}.
\end{aligned}
\end{equation}
The last constraint lets a buyer with \(k\) high report \(j\)
instead. The preceding constraint bounds the utility from hiding
all items in \(A\). Any forty large items have total difference
at least \(T=120M\). Beyond forty, each additional item increases
the right side by its full difference, which bounds its contribution
on the left. Thus the constraint holds for every \(A\), and we
can compute \(J\) in polynomial time by \technique{rational linear programming}.

To extend the pure reports we require that each of their offers respect
the upper bound in \eqref{eq:band} at every possible higher type.
Equivalently, for every pure report \(r\) and every set \(A\) of
items outside \(r\), we require
\begin{equation}\label{ext:pure}
 u(r)+\sum_{i\in A}y_i(r)\le C(r\cup A).
\end{equation}
The comparison in the other direction allows the average error
\(\eta\) in this upper bound.

\begin{lemma}\label{lem:extension}
Every incentive compatible, individually rational table with
\(u(S)\le C(S)+q_S\), \(q_S\ge0\) and \(\E q_S\le\eta\)
satisfies
{\boldmath
\begin{equation}\label{ext:upper}
 \frac{\mathcal V(u,y)}{P_{\rm low}}
 \le V_0+J+\frac{300K^2}{M}
       \bigl(K+\E_r[E_r+\epsilon_r]\bigr)+2|\lambda|\eta .
\end{equation}}
The errors on the pure reports and their extensions satisfy
\begin{equation}\label{ext:rare}
 \E_r\epsilon_r\le
 \frac{\eta}{P_{\rm low}}
 \sum_{\substack{A\subseteq[m]\\ |A|\le42}}
        \prod_{i\in A}\frac{1-p_i}{p_i}.
\end{equation}
Conversely, suppose the pure reports are individually rational,
satisfy the incentive constraints among themselves and obey
\eqref{ext:pure}. If \(W_{\rm s}+E_*\le M/10\), they extend
to a table satisfying \eqref{eq:binary} and \eqref{eq:band} with
{\boldmath
\begin{equation}\label{ext:lower}
 \frac{\mathcal V(u,y)}{P_{\rm low}}
 \ge V_0+J-\frac{300K^2}{M}(K+E_*).
\end{equation}}
\end{lemma}

\begin{proof}
\emph{The cost of errors on rare reports.}
For fixed \(A\), the map \(r\mapsto r\cup A\) is injective on
pure reports disjoint from \(A\). Write \(\pi\) for the prior on
reports. Independence gives the following \technique{change of measure}.
\[
 \sum_{r:r\cap A=\varnothing}\frac{\pi(r)}{P_{\rm low}}q_{r\cup A}
  =\frac{1}{P_{\rm low}}\prod_{i\in A}\frac{1-p_i}{p_i}
      \sum_{r:r\cap A=\varnothing}\pi(r\cup A)q_{r\cup A}
  \le\frac{\eta}{P_{\rm low}}\prod_{i\in A}\frac{1-p_i}{p_i}.
\]
Here both sums range over pure reports. Bounding the maximum in
\(\epsilon_r\) by the sum over all eligible \(A\) gives
\eqref{ext:rare}. Its multiplier is polynomial when the high
probabilities have inverse polynomial lower bounds.

\emph{Two or more large items high.}
With \(b\) large items high, \(C(S)\le(61+25b)M\).
Since the weights of all low items sum to at most \(K\) and
\(y_i(S)\le25M\), the absolute value of the objective on that report
is at most \((61+25b)KM+|\lambda|q_S\).
The weight of all sets of \(b\) high large items is at most
\((K/M)^b/b!\) by the \technique{multinomial expansion}. Thus their total
contribution for \(b\ge2\) has absolute value at most
\begin{equation}\label{ext:many}
 KM\sum_{b\ge2}(61+25b)\frac{(K/M)^b}{b!}
   +\frac{|\lambda|\eta}{P_{\rm low}}
 \le\frac{70K^3}{M}+2|\lambda|\eta ,
\end{equation}
where we used \(K/M\le1/10\).

\emph{One large item high in an arbitrary table.}
We fix a pure report \(r\) and take
\(h_j=u(r\cup\{j\})\) and \(Y_{jk}=y_k(r\cup\{j\})\).
Comparing two reports with different high large items gives
the last inequality in \eqref{ext:lp}. The other comparisons in
\eqref{eq:binary} give
\[
\begin{aligned}
 u(r)+y_j(r)&\le h_j\le u(r)+d_j,\\
 h_j+\sum_{k\in A}Y_{jk}
    &\le u(r\cup\{j\}\cup A)
     \le H+(d_j+D_A-T)_++W_{\rm s}+\epsilon_r
       \qquad (|A|\le40).
\end{aligned}
\]
The second line uses at most 41 additions to \(r\).
Consequently each violation is bounded by
\(b_r=W_{\rm s}+E_r+\epsilon_r\).

We use a \technique{convex combination} with \(h_j=3d_j/4\), \(Y_{jk}=0\).
At this point every inequality other than the bounds on \(Y\)
has slack at least \(3M/4\), and the original \(Y\) already
satisfies its bounds. Giving this point weight
\(\alpha_r=\min\{1,2b_r/M\}\) therefore yields a feasible solution.
For the cost of mixing we must allow \(h_j\) to be very large.
Since \(h_j\le H+\epsilon_r\), the change in the objective of
\eqref{ext:lp} is at most
\begin{equation}\label{ext:mix}
 60K\sum_{j\in\mathcal B}\omega_j\,\alpha_r(M+b_r)
 \le \frac{180K^2 b_r}{M}.
\end{equation}
Indeed, \(\min\{1,2b_r/M\}(M+b_r)\le3b_r\), so the estimate
uses only the first moment of \(b_r\). The omitted small items
contribute at most \(W_{\rm s}^2\sum_j\omega_j\le K^3/M\).
Averaging over \(r\) and adding \(V_0\) and \eqref{ext:many}
gives \eqref{ext:upper}.

\emph{Extending the pure reports.}
We now start from an optimizer of \eqref{ext:lp} and give the
same slack point weight \(2(W_{\rm s}+E_*)/M\). This ensures
\[
 d_j/2+W_{\rm s}+E_*\le h_j\le d_j.
\]
For every small-item report \(r\), we assign utility \(h_j\)
at \(r\cup\{j\}\), use \(Y_{jk}\) for each other large item,
and give no small item reported low. As always, we give every
item reported high.

Consider a buyer with high set \(t\cup\{j\}\), where \(t\) contains
only small items. Her utility from a pure report \(r\) is at most
\[
 u(r)-D_{r\setminus t}+\sum_{i\in t\setminus r}y_i(r)+y_j(r)
 \le d_j/2+E_*+W_{\rm s}\le h_j ,
\]
since \(D_r/2+D_{t\setminus r}\le W_{\rm s}\).
In the reverse direction the buyer gets at most \(h_j-d_j\le0\).
Among reports with one high large item, changing the small-item
report can only cost the buyer the differences of the items she
falsely reports high. Changing the large item as well is covered
by the last constraint in \eqref{ext:lp}.

\emph{All remaining reports.}
We show that every offer already specified gives utility at most
\(C(S)\) to any type \(S\). For a type containing the reported
high set, this follows from \eqref{ext:pure} for a pure report
and from \eqref{ext:lp} for a report with one large item high,
since the latter gives no small item reported low. For a general
type we first add the items falsely reported high. Removing them
again reduces the utility from the offer by their full differences,
while \(C\) decreases by at most that amount.

For the remaining types we take the \technique{upper envelope}.
Set \(u(S)\) equal to the maximum of \(L(S)\) and the
utilities these offers give type \(S\). On the specified reports
\(L(S)=0\), so the comparisons above preserve the assigned
utilities. Every function in the maximum increases by between
zero and \(d_i\) when item \(i\) becomes high. The same holds for
their maximum, which also lies in the band \eqref{eq:band}.
On each new report \(S\) we give exactly the items in \(S\) and charge
their reported value less \(u(S)\). A type \(S'\) who uses this report
gets \(u(S)-D_{S\setminus S'}\le u(S\cap S')\le u(S')\).
Deviations to previously specified reports are covered by the maximum.

The cost of mixing is bounded by \eqref{ext:mix} with \(b_r\)
replaced by \(W_{\rm s}+E_*\). Applying \eqref{ext:many} with
zero error gives
\[
 \frac{\mathcal V(u,y)}{P_{\rm low}}
 \ge V_0+J-\frac{180K^2(W_{\rm s}+E_*)+70K^3}{M}
 \ge V_0+J-\frac{300K^2(K+E_*)}{M}.\qedhere
\]
\end{proof}

%% file: binary-upper.tex
\section{A Single-Exponential Algorithm for Two Values per Item}\label{app:binaryupper}

\begin{proof}[Proof of Theorem~\ref{thm:binaryupper}]
We replace a group of items by one item that is high whenever any
member is high. Two features make this possible. We choose groups
in which two high values rarely occur together. We also round the
values so that the identity of a single high item can be averaged
out of every incentive constraint. When we return to the original
items, we must still allow the buyer to hide several at once.

\proofstep{Items sold separately or in a bundle}
We measure values and payments in units of the revenue from separate
sales, \(\sum_i\max\{a_i,p_i(a_i+d_i)\}\). In these units
\[
  \sum_i a_i\le1,\qquad \sum_i p_i d_i\le1,\qquad
  1\le R\le W=\sum_i(a_i+p_i d_i)\le2.
\]
Let \(Q\) be the smallest power of two at least \(32/\varepsilon\)
and put \(\delta=1/Q\). We sell each item with \(d_i>Q\) or
\(a_i>Qp_i\) separately at its best price. Their high probabilities
sum to at most \(2\delta\).

Separating item \(i\) costs at most \(p_i W\). In an optimal table,
let \(x\) be the delivery probability of \(i\) when low and the other
values are \(v\). Restricting to low reports of \(i\) and deducting
\(a_i x\) from each payment gives a feasible mechanism for the other
items. Its expected revenue is at most their optimum by independence.
When \(i\) is high, the buyer can
hide \(i\) and obtain utility at least \(d_i x\), so the payment is
at most \(a_i+d_i+\sum_j v_j-d_i x\). The expected
contribution from \(\sum_j v_j\) on high reports is at most \(p_i W\),
and
\[
 (1-p_i)a_i x+p_i(a_i+d_i-d_i x)
 \le \max\{a_i,p_i(a_i+d_i)\}.
\]
Applying this bound one item at a time costs at most \(4\delta\).

Of the remaining items we bundle all those with \(d_i\le\delta^3\).
Their total value has mean \(w\le2\) and variance at most
\(\delta^3\sum_i p_i d_i\le\delta^3\) by independence.
By \technique{Chebyshev's inequality} the price \((w-\delta)_+\)
earns at least \(w-3\delta\). The marginal mechanism argument in the
proof of Corollary~\ref{cor:regret} bounds the bundle's contribution beyond
the optimum for the other items by \(w\).

\proofstep{Rounding the two values}
From now on reports refer only to the remaining items. They satisfy
\(\sum_i p_i\le Q^3\) since every \(d_i>\delta^3\).
We round both the difference and the ratio of the low value to the
high probability on a grid of width \(b=\delta^4\). Put
\[
 d'_i=b\lfloor d_i/b\rfloor,\qquad
 a'_i=a_i d'_i/d_i,\qquad
 r_i=b\lfloor a'_i/(b p_i)\rfloor,\qquad
 \widetilde a_i=r_i p_i .
\]
Since \(d'_i\ge(1-\delta)d_i\), multiplying \(u,y\) by \(1-\delta\)
preserves \eqref{eq:binary} for the new differences. At low values
\(a'_i\), the ratios \(a'_i/d'_i\) are unchanged, so
\eqref{eq:revenue} gives a loss of at most \(\delta W\).
Lowering both values by \(a'_i-\widetilde a_i\) and deducting that
amount per delivery preserves every utility and costs at most
\(b\sum_i p_i\le\delta\).

\proofstep{Grouping items}
Within each class with the same \((d'_i,r_i)\), we give every
item with \(p_i>b/2\) its own group. We add the others to a group
until their probabilities sum to at least \(b/2\), then start a
new group. Write \(t_g=\sum_{i\in g}p_i\) for the sum in group \(g\).
Each nonsingleton group has \(t_g\le b\), and at most one group per
class has \(t_g<b/2\). Both grid coordinates are at most \(Q\) and
the first is positive. The number \(G\) of groups therefore satisfies
\[
 G\le 2Q^3/b+Q^5(Q^5+1)\le 4Q^{10}.
\]
Write \(\Delta_g,r_g\) for the common grid coordinates in group \(g\).
We create one independent item per group, with low value \(A_g\),
difference \(\Delta_g\) and high probability \(z_g\), where
\[
  A_g=\sum_{i\in g}\widetilde a_i=r_g t_g,\qquad
  z_g=1-\prod_{i\in g}(1-p_i).
\]

\proofstep{The cost of retaining one high item}
For the comparison, change the joint law of the rounded items within
each group. With probability \(z_g\) exactly one item is high, chosen
with probabilities \(p_i/t_g\). Otherwise all are low. The groups
remain independent.

We use a \technique{coupling} independently across groups. Match all the
mass on the all-low outcome in each group. In a nonsingleton group
the old and new probabilities that only \(i\) is high are
\[
 p_i\prod_{j\in g\setminus\{i\}}(1-p_j)
 \quad\text{and}\quad p_i z_g/t_g .
\]
Both are at least \((1-b)p_i\), the first by the union bound and
the second by summing the first bound over \(i\) to get
\(z_g\ge(1-b)t_g\). Match this common mass for each \(i\), and
match singleton groups exactly. The unmatched mass in group \(g\)
is at most \(bt_g\). In the old law the probability that \(i\) is
high and its own group is unmatched is at most \(bp_i\).

We keep an optimal table for the rounded items, with all reported
high items delivered and \(u(\varnothing)=0\). Its payments are
nonnegative since \eqref{eq:binary} bounds utility by the sum of the
reported high differences. By participation the loss is at most
the old expected value on outcomes with any unmatched group.
For each high item, we count mismatches in other groups by independence
and use the preceding bound for its own group. This gives a loss of
at most
\[
  W b\sum_g t_g+b\sum_i p_i d'_i\le 2\delta+b\le3\delta .
\]

\proofstep{Averaging over the identity of the high item}
Independently in each group we draw \(I_g\) with probabilities
\(p_i/t_g\). For a report \(T\) of high groups, let
\(S(T)=\{I_g\mid g\in T\}\). Under the group distribution this
gives exactly the changed law. From the rounded table \(u,x\) define
\[
 \bar u(T)=\E u(S(T)),\qquad
 \bar x_g(T)=\E x_{I_g}(S(T)).
\]
Using the same draws for every report, we can average
\eqref{eq:ic} for any two reports. In each group where they differ
only \(I_g\) changes value, by exactly \(\Delta_g\), so the averages
satisfy \eqref{eq:ic} for the group items. Participation is preserved.

When \(g\notin T\), the report \(S(T)\) is independent of \(I_g\).
This is why we rounded the ratio \(a'_i/p_i\). It gives
\[
 A_g\bar x_g(T)
   =\E\sum_{i\in g}r_g p_i x_i(S(T)).
\]
When \(g\in T\), the group item is delivered for sure. Its value
\(A_g+\Delta_g\) covers the entire group on \(S(T)\). Utilities are
unchanged in expectation, so the group table earns at least as much
as the rounded table under the changed law.

\proofstep{Implementing a group table on the original items}
We now take an optimal group table \(\widehat u,\widehat x\) with
full delivery of high items. Given an original report \(S\), let
\(T=\{g\mid S\cap g\ne\varnothing\}\). This report has exactly the
group distribution under truthful play. Deliver every item in
groups in \(T\). In the other groups give item \(i\in g\) probability
\(\Delta_g\widehat x_g(T)/d_i\). Set utility to
\[
 u(S)=\widehat u(T)+\sum_{i\in S}d_i-\sum_{g\in T}\Delta_g
\]
and charge the reported expected allocation value less this utility.
The extra utility is nonnegative because every high group has a
high item with \(d_i\ge\Delta_g\).

We check both constraints in \eqref{eq:binary}. Adding one high item
in an already high group raises utility by \(d_i\). In a newly high
group the increase lies between \(d_i-\Delta_g\) and \(d_i\).
For a joint addition, items in already high groups contribute their
full differences. In each newly high group \(g\), let \(J_g\) be the
items added. The joint constraint on the group table bounds the
remaining increase from below by the sum over these groups of
\[
 \Delta_g\widehat x_g(T)+\sum_{i\in J_g}d_i-\Delta_g
 \ \ge\ |J_g|\Delta_g\widehat x_g(T)
 =\sum_{i\in J_g}d_i x_i(S).
\]
Thus even a buyer with several high items in one group has no
profitable deviation.

For \(g\notin T\), the original allocation contributes at least
\(A_g\widehat x_g(T)\) in value since \(a_i\Delta_g/d_i=a'_i\ge
\widetilde a_i\). For \(g\in T\), subtracting the extra utility
leaves \(\sum_{i\in g}a_i+\Delta_g\ge A_g+\Delta_g\).
The payment therefore covers the group payment on every report.
Combining the three sales on disjoint sets of items preserves
feasibility and gives revenue at least
\[
 R-7\delta-3\delta-3\delta\ge(1-\varepsilon)R.
\]

\proofstep{Running time}
For the \(G\) group items we maximize \eqref{eq:revenue} subject to
\eqref{eq:binary} and nonnegative utilities. The rational linear
program has \(O((G+1)2^G)\) variables and \(O((G+1)2^G+3^G)\)
constraints. The coefficients have bit length polynomial in \(L\)
since the group probabilities and the report probabilities use
products over disjoint sets of original items. By polynomial-time
\technique{linear programming}, the table and its construction
time are polynomial in \(L,2^G\). Each report uses one table entry.
We restore the monetary unit and draw each delivery with its rational
probability by rejection sampling from fair bits. As \(Q<64/\varepsilon\),
the expected time for construction and for each draw is
\[
 L^{O(1)}2^{O(G)}\le L^{O(1)}2^{O(\varepsilon^{-10})}.\qedhere
\]
\end{proof}

%% file: finite.tex
\section{An Algorithm for Finite Lists of Values}\label{app:finiteupper}

\subsection{Reserving Part of Each Item for High Values}

A high value of a single item can account for substantial revenue
even if it occurs very rarely. We first truncate the values. For
each item we reserve part of its delivery probability for a separate
sale above the truncation point. We optimize the reserved shares
and the menu for the truncated values together.

\begin{proof}[Proof of Theorem~\ref{thm:finiteupper}]
Write \(A\) for the sum of the optimal separate revenues. If
\(A=0\) we give the buyer nothing. Otherwise measure all values
and payments in units of \(A\) plus the expected sum of the values
truncated at \(A\). Denote the rescaled values by \(V_i\), and the
rescaled separate revenue by \(a\). Then \(R\ge1/9\) in these units.
Indeed, \(\sum_i\min(V_i,a)\) has mean \(1-a\) and variance at
most \(a(1-a)\). For \(a<1/9\), selling the bundle at half the
mean succeeds with probability at least \(1/2\) by Chebyshev's
inequality. Otherwise separate sales suffice. Integrating
\(\sum_i\Pr(V_i\ge y)\le a/y\) from \(a\) gives
\[
 \sum_i\E\min(V_i,y)\le 2+\log y\qquad(y\ge1).
\]

Take \(\gamma=\varepsilon/1000\) and \(B=\gamma^{-8}\).
Write \(Z_i=\min(V_i,B)\), \(q_i=\Pr(V_i\ge B)\), and let
\(r_i=\max_{t\ge B}t\Pr(V_i\ge t)\), attained at \(t_i\).
We may take \(t_i=B\) for an empty tail. Thus
\(\sum_i r_i\le1\), \(\sum_i q_i\le1/B\) and
\(\sum_i\E Z_i\le 2+\log B\le1/\gamma\).

For caps \(c_i\in[0,1]\), let \(R_c(Z)\) be optimal revenue subject
to \(x_i\le c_i\) in every option. The finite direct mechanism
program attains its optimum, also when we optimize over the caps.
The objective below is the modified revenue of Kothari et
al.~\cite[Definitions~6.4--6.5 and Theorem~8.30]{kms19}.
For a fixed menu we can take \(c_i\) to be its largest delivery
probability for item \(i\). The remaining share \(1-c_i\) earns
\(r_i\) per unit in a separate sale. We prove the bounds
\begin{equation}\label{eq:tails}
 (1-\gamma)R-8\gamma\le
 \max_c\left\{R_c(Z)+\sum_i(1-c_i)r_i\right\}\le R .
\end{equation}

\proofstep{Selling the reserved shares}
Take a capped menu with utility \(u\). For any reported vector
\(v\) put \(z_i=\min(v_i,B)\). Give the buyer utility
\[
 u(z)+\sum_i c_i(v_i-B)_++\sum_i(1-c_i)(v_i-t_i)_+ .
\]
For each option the slope in coordinate \(i\) goes from its
allocation \(x_i\) to \(c_i\) at \(B\), then to one at \(t_i\).
The displayed utility is the maximum of these convex functions.
Choose a best capped option at \(z\), use the indicated right
slopes as allocations and charge their value less utility.
The subgradient inequality gives truthfulness, and exit ensures
participation. The payment increases by
\(\sum_{v_i\ge B}B(c_i-x_i)+\sum_{v_i\ge t_i}(1-c_i)t_i\).
Its expectation gives the upper bound in~\eqref{eq:tails}.

\proofstep{Bounding the revenue above the cutoff}
As in~\cite[Lemma~7]{lsx26}, we bound the revenue from each
increase in the probability of delivering item \(i\). Here we
price these increases on the axis where only \(i\) has value.
Take a finite optimal menu for \(V\), keeping exit and removing
negative prices. At ties on an axis take the largest allocation of
the item valued on that axis. On the axis where only item \(i\) has positive
value \(y\), let \(u_i(y)\) be the maximum utility, \(l_i(y)\)
its right derivative and \(P_i(y)=yl_i(y)-u_i(y)\) the price.
Set \(T=(1+\gamma^2)B\) and \(\alpha_i=l_i(T)\).
Write \(R_0\) for the unconditional contribution from types
whose values are all below \(B\).

For any other type, choose a largest coordinate \(V_i=y\), breaking
ties by index. Write \(S_i=\sum_{j\ne i}V_j\). Comparing its
option \((x,p)\) to the axis optimum at \(y\), and using this
option on the axis at \(y'=(1+\gamma^2)y\), gives by convexity
\[
 x_i\le l_i(y')+S_i/(\gamma^2y),\qquad
 p\le P_i(y')+(1+\gamma^{-2})S_i .
\]
On this event \(S_i=\sum_{j\ne i}\min(V_j,y)\). Dropping the
largest-coordinate restriction after truncating, independence
bounds the total contribution of the \(S_i\)'s by
\[
 \sum_i\E[\ind_{\{V_i\ge B\}}(2+\log V_i)]
 \le (2+\log B)/B+\int_B^\infty y^{-2}\,dy .
\]
Here we integrate only over \(V_i\ge B\). An upward jump in
\(l_i\) at \(t>T\) increases the axis price by \(t\) times the
jump. Its expected contribution is at most
\((1+\gamma^2)r_i\) times that jump. Summing gives
\begin{equation}\label{eq:axis}
 R\le R_0+\sum_i q_i P_i(T)
 +(1+\gamma^2)\sum_i(1-\alpha_i)r_i+4\gamma^5 .
\end{equation}

\proofstep{Choosing caps for comparison}
Cap every allocation of item \(i\) at
\(c_i=\min\{1,\alpha_i+\gamma\}\), leaving prices unchanged.
Add the option delivering only \(i\) with probability \(\alpha_i\)
at price \(P_i(T)\) for each \(i\). Each option is weakly worse for
the buyer than an original option at the same price. We compare
with one of these new options at each truncated report, then
discount all prices by the factor \(1-\gamma\).

If every value is below \(B\), use the buyer's original choice
with allocations capped. Comparing that choice on the axis at
\(T\) gives \(x_i\le\alpha_i+S_i/(T-V_i)\). A cut therefore
requires \(S_i>\gamma^3 B\). The expected utility loss on these
reports is at most
\[
 \sum_i\E Z_i\Pr\left(\sum_{j\ne i} Z_j>\gamma^3B\right)
 \le \frac{(\sum_i\E Z_i)^2}{\gamma^3B}\le\gamma^3
\]
by independence and Markov's inequality.

If only \(i\) reaches \(B\), use its new single-item option.
Moving down the axis from \(T\) to \(B\) loses at most
\(\gamma^2B\) against the best option. The other values add at most
\(\sum_{j\ne i}Z_j\) to the shortfall. The expected shortfall on
these reports is at most \(\gamma^2+1/(\gamma B)\).
With two or more values reaching \(B\) use only nonnegativity of
revenue. Since \(P_i(T)\le T\), omitting these reports from
\(\sum_i q_i P_i(T)\) costs at most \(T(\sum_i q_i)^2\le2/B\).

By the discount argument in Corollary~\ref{cor:regret}
(see also~\cite[Section~6.1]{lsx26}), the original price of
the chosen option is at least the comparison price less the
utility shortfall divided by \(\gamma\). Hence
\[
 R_c(Z)\ge(1-\gamma)\left(
 R_0+\sum_i q_iP_i(T)-2/B
 -\frac{\gamma^3+\gamma^2+1/(\gamma B)}{\gamma}\right).
\]
Adding the reserved revenues and using \(c_i\le\alpha_i+\gamma\)
in~\eqref{eq:axis} gives the lower bound in~\eqref{eq:tails}.

\proofstep{The bounded problem}
Use \(X_i=Z_i/B\) and \(\sigma_i=r_i/B\). We have independent
\(X_i\in[0,1]\) with \(\sum_i\E X_i\le1\) and nonnegative costs
with \(\sum_i\sigma_i\le1\). We seek the value
\begin{equation}\label{eq:cappedgoal}
 \Psi=\max_{0\le c\le1}\left\{R_c(X)-\sum_i\sigma_i c_i\right\}.
\end{equation}
The maximum in~\eqref{eq:tails} is \(B\Psi+\sum_i r_i\).
Apply Lemma~\ref{agg:bounded} below with
\(\eta=\gamma/B=(\varepsilon/1000)^9\). Neither truncation nor scaling
increases a support size. The additional operations take polynomial
time in the input and menu lengths. Scaling the prices back and
selling the reserved shares gives revenue at least
\[
 (1-\gamma)R-8\gamma-B\eta\ge (1-\varepsilon)R.\qedhere
\]
\end{proof}

%% file: aggregated.tex
\subsection{Grouping Items by Their High Values}\label{app:groups}

We solve \eqref{eq:cappedgoal} by giving all items in a group the
same allocation probability in each option. The buyer then cares
only about the total value of each group. We use the position
sampling and averaging argument of \cite[Lemmas~4 and~5]{lsx26}
to compare these options with an unrestricted menu. The number of
groups depends on how we describe the distribution of high values.
We record where its cumulative \emph{expected value} crosses a
grid. Convexity of the buyer's utility lets us bound the loss by
the grid spacing even when there are many possible values.

\begin{lemma}\label{agg:bounded}
For \(0<\eta<1\), we can choose caps and a truthful, individually
rational menu whose revenue after deducting the cost of the caps
is at least \(\Psi-\eta\). Construction and evaluation take
\[
 L^{O(1)}\exp\!\left(\exp\!\left(O(\eta^{-4}\log(2/\eta))\right)\right)
\]
bit operations. With at most \(k\) values per item the bound is
\(L^{O(1)}\exp\!\left((2(k+1)/\eta)^{O(k)}\right)\).
\end{lemma}

\begin{proof}
\proofstep{Comparing utilities at two values}
For a finite menu with nonnegative prices and an exit option, write
\(f(v)\) for the buyer's maximum utility at \(v\). To compare menus
using only expected utilities, we use a discount
\(\theta=\eta/10\), put \(\beta=1-\theta\), and set
\[
 S(f,X)=\frac{\E[\beta f(X)-f(\beta X)]}{\theta}.
\]
Any option \((x,p)\) chosen at \(v\) gives
\(f(\beta v)\ge\beta f(v)-\theta p\), so revenue is at least
\(S(f,X)\). Conversely, multiply the prices of a menu attaining
\(R_c(X)\) by \(\beta\) and let \(f\) be the resulting utility.
The option originally chosen at \(v\) is now optimal at \(\beta v\).
Evaluating it at \(v\) gives \(S(f,X)\ge\beta R_c(X)\).
Both comparisons preserve the caps. We can take the original menu
finite by retaining a chosen option per type and exit. Removing
negative prices weakly increases revenue.

\proofstep{Separating low and high values}
We allow error of order \(\rho=\theta\eta/100\) in each expected
utility. We choose \(r\) disjoint intervals. A second integer
\(s\) bounds the number of increases we must record for an item.
We use the same pair throughout the construction.
\[
 (r,s)=
 \begin{cases}
  (\lceil1/\rho\rceil,\lceil4/\rho^2\rceil)
     &\text{for arbitrary supports},\\
  (k+1,k)&\text{for at most \(k\) values per item}.
 \end{cases}
\]
Set \(A=16r/\rho\). To leave room for concentration within every
group, we use the intervals \((\ell_j,h_j]\) with
\[
 h_j=A^{-32s-8(j-1)},\qquad \ell_j=A^{-8}h_j
 \qquad(1\le j\le r).
\]
For arbitrary supports choose one interval for all items whose
contribution to \(\sum_i\E X_i\) is at most \(1/r\le\rho\).
Such an interval exists by disjointness. For bounded supports
choose for each item an interval containing none of its values.
We group items only within the same choice of \(j\).

For item \(i\) with interval \((\ell_j,h_j]\), draw \(H_i\) with the
law of \(X_i\ind_{\{X_i>h_j\}}\). Independently draw \(U_i^0\)
with the conditional law of \(X_i\ind_{\{X_i\le\ell_j\}}\) given
\(X_i\le h_j\), using zero if the conditioning event is null.
Take independent draws across items. To control both high values
and cap costs by the low means, set
\[
 U_i=U_i^0+\rho(\E H_i+\sigma_i),\qquad \mu_i=\E U_i .
\]
We omit items with \(\mu_i=0\), assigning cap zero to them.
Indeed, after deleting the chosen intervals their values and costs
are zero. In comparisons with the original menu we keep a zero
coordinate for each omitted item.
The variable \(H_i+U_i^0\ind_{\{H_i=0\}}\) recovers the law after
deletion. Restoring \(U_i^0\) on a high draw costs at most
\(\ell_j\Pr(H_i>0)\le A^{-8}\E H_i\) in expectation. Including
the deletion and the shifts gives a coupling satisfying
\begin{equation}\label{agg:split}
 \E\|X-U-H\|_1\le4\rho,\qquad
 \sum_i\mu_i\le3,\qquad \sum_i\E H_i\le1 .
\end{equation}

\proofstep{Rounding cumulative expected values}
Within interval choice \(j\), take the grid
\(h_j=t_1<\cdots<t_n=1\) of ratio \(1+\rho\), shortening the last
step. With \(K=\lceil3/\rho\rceil\), round the cumulative expected
values in units of \(\mu_i/K\). Write
\[
 B_{ia}=\frac1K\left\lfloor
 \frac K{\mu_i}\E[H_i\ind_{\{H_i\le t_a\}}]\right\rfloor,
 \qquad B_{i0}=0 .
\]
Independently across items and of \(U\), draw \(J_i\) with
\[
 \Pr(J_i=t_a)=\frac{\mu_i(B_{ia}-B_{i,a-1})}{t_a}
 \qquad(1\le a\le n),
\]
putting the remaining probability at zero. To see that it is
nonnegative, move mass \(y\Pr(H_i=y)\) from each positive \(y\)
to the next grid point at or above \(y\). Both this move and
rounding the cumulative masses down decrease their integral
against the decreasing function \(1/y\), by summation by parts.
In particular \(\Pr(J_i>0)\le\Pr(H_i>0)\) and
\(\E J_i\le\E H_i\).

For any convex, coordinatewise nondecreasing function \(F\)
that is \(1\)-Lipschitz in each coordinate, we claim
\begin{equation}\label{agg:round}
 |\E F(U+H)-\E F(U+J)|\le 2\rho .
\end{equation}
Replace one coordinate at a time, fixing its low value and the
other coordinates at a vector \(v\). By convexity the slope
\(\psi(y)=(F(v+ye_i)-F(v))/y\), for the \(i\)th unit vector \(e_i\),
is nondecreasing on \(y>0\) and belongs to \([0,1]\).
The expected increment is its integral against the masses above.
Moving \(y\) up to \(t_a\) changes the slope by at most
\(1-y/t_a\le\rho\), by the Lipschitz bound. If \(E_a\) is the
amount rounded off the cumulative mass at \(t_a\), the remaining
change, up to sign, is
\[
 E_n\psi(t_n)-\sum_{a<n}E_a\bigl(\psi(t_{a+1})-\psi(t_a)\bigr).
\]
Both terms lie in \([0,\mu_i/K]\). Summing
\(\rho\E H_i+\mu_i/K\) over items gives \eqref{agg:round}.

\proofstep{Counting groups}
Within each choice of \(j\), items belong to the same class if
they have the same sequence \((B_{ia})_a\) and the same integer
\(\lfloor\sigma_i/(\rho\mu_i)\rfloor\). The sequence \(KB_{ia}\)
is nondecreasing with integer entries at most \(K/\rho\).
It has at most \(s\) increases, by this bound in the general case
and by the support size in the other case. Since \(s\le A^2\),
the grid length satisfies
\[
 n\le 2+2(32s+8r)\log(A)/\rho\le A^6 .
\]
Recording the position and height of each increase and allowing
unused positions bounds the number of classes by
\[
 (1+\lfloor\rho^{-2}\rfloor)
 (1+n\lfloor K/\rho\rfloor)^s\le A^{12s}\le 1/h_j.
\]
The last inequality explains why we start at \(A^{-32s}\).

To keep simultaneous high values rare, set \(b_j=\rho^2 h_j/16\).
Make each item with \(\mu_i>b_j/2\) a singleton. Within each class
accumulate the remaining items until their mean reaches \(b_j/2\),
then start another group. Write \(\mathcal G\) for the groups,
\(\mu_g=\sum_{i\in g}\mu_i\) for a group's mean and
\(U(g)=\sum_{i\in g}U_i\). Every nonsingleton has \(\mu_g\le b_j\).
At most one group per class falls short of \(b_j/2\), so the
number \(a_j\) of groups for interval \(j\) is at most
\(6/b_j+1/h_j\). Independence and
\(\operatorname{Var}(U_i)\le\ell_j\mu_i\) now give
\begin{equation}\label{agg:low}
 \Delta=\sum_g\E|U(g)-\mu_g|
 \le\sqrt{3\sum_j a_j\ell_j}\le\rho^2 .
\end{equation}

\proofstep{Placing one high value in each group}
Write \(\pi_g=\sum_{i\in g}\Pr(J_i>0)\) and
\(\nu_g=\sum_{i\in g}\E J_i\). For a nonsingleton,
\(\pi_g\le\nu_g/h_j\le\mu_g/(\rho h_j)\le\rho/16\).
Independently across groups draw \(T_g\) with probability
\(\sum_{i\in g}\Pr(J_i=t)\) at each \(t>0\) and the rest at zero.
For \(W=\sum_g T_g\), retain the vector \(Z=T\ind_{\{W\le4/\rho\}}\).
Our linear program uses the group values \(Y=\mu+Z\), where
\(\mu=(\mu_g)_g\).

To relate these values to the original buyer, draw a location
\(I_g\) in each group, independently conditional on \(U\), with
probabilities \(\omega_i=U_i/U(g)\) for \(i\in g\). Use a fixed
location if the denominator vanishes. We take \((U,I)\) independent
of \(T\). For a vector \(z\) of high values, put
\[
 \widetilde X_i(z)=U_i+z_g\ind_{\{I_g=i\}}\quad(i\in g).
\]
We couple \(U+J\) and \(\widetilde X(Z)\) at expected \(\ell_1\) distance
at most \(2\rho\). Their low draws may differ.

First replace the independent high values in each group by
mutually exclusive ones with the same marginals. Match all draws
with exactly one positive entry. By independence the remaining
expected high value is at most \(\pi_g\nu_g\) on the original side
and hence also on the new side, since the means agree. Singletons
cost nothing, giving total cost at most \(\rho/8\).
Given the positive value \(T_g=t\), the location now has law
\((\mu_i/\mu_g)_{i\in g}\), since \(\Pr(J_i=t)/\mu_i\) is constant
within each class.

To move this location to \(I_g\), use a maximal coupling with
the law \((\E\omega_i)_{i\in g}\). The identity
\(U_i=\omega_i U(g)\) gives
\[
 \sum_{i\in g}|\E\omega_i-\mu_i/\mu_g|
 \le \E|U(g)-\mu_g|/\mu_g .
\]
A mismatch costs \(2t\), so the expected cost summed over groups
is at most \(\Delta/\rho\le\rho\), since \(\nu_g\le\mu_g/\rho\).
For the required independence, first draw \(U,I\), then sample
the old location conditional on \(I_g\) under the coupling.
In a nonsingleton with \(T_g>0\), redraw the old low vector
independently so it reveals nothing about that location. Elsewhere
keep the same low vector. Redrawing costs at most
\(2\sum_{g:\,|g|>1}\pi_g\mu_g\le\rho^2/8\), by
\(\pi_g\le\nu_g/h_j\) and \(\mu_g\le b_j\).
Independence, \(T_g\le1\) and \(\E W\le1\) imply
\(\E W^2\le2\). Truncation costs at most
\(\E[W\ind_{\{W>4/\rho\}}]\le\rho/2\), giving the claimed total.

Write \(\bar X_g=\sum_{i\in g}X_i\). For every function \(F\)
as in \eqref{agg:round}, the splitting, rounding and coupling
estimates give
\begin{equation}\label{agg:compare}
 |\E F(X)-\E F(\widetilde X(Z))|\le12\rho,\qquad
 |\E F(\bar X)-\E F(Y)|\le12\rho ,
\end{equation}
with \(F\) in the corresponding dimension. Indeed, composing a
function of group totals with summation preserves the hypotheses
of \eqref{agg:round}. Replacing \(U(g)\) by \(\mu_g\) in those
totals costs at most \(\Delta\). Both estimates apply to menu
utilities and to their compositions with multiplication by \(\beta\).

\proofstep{Averaging the chosen options}
Fix an item menu of utility \(f\) with caps \(c_i\). For each
possible vector \(z'\) of retained highs let \((x^{z'},p^{z'})\)
be the option chosen at \(\widetilde X(z')\), with fixed tie breaking.
Offer the group buyer the options
\[
 q_g^{z'}=\E x^{z'}_{I_g},\qquad \bar p^{z'}=\E p^{z'},
\]
together with exit. Denote the resulting utility by \(f_*\).
Using the same \(U,I\) at every pair \(z,z'\) gives
\begin{equation}\label{agg:average}
 \big|\E[\widetilde X(z)\cdot x^{z'}]-(\mu+z)\cdot q^{z'}\big|
 \le\Delta+\rho/4\le\rho .
\end{equation}
The high contributions agree exactly. If \(z'_g=0\), conditioning
on \(U\) and the locations outside \(g\) fixes \(x^{z'}\). The low
contribution in \(g\) is then \(U(g)\) times the conditional mean
of \(x^{z'}_{I_g}\). Replacing \(U(g)\) by \(\mu_g\) costs at most
the group's term in \(\Delta\). The same calculation applies to
singletons. For the other groups both expected low contributions
lie in \([0,\mu_g]\). Their total error is at most
\(\sum_{g:\,|g|>1,\,z'_g>0}\mu_g
 \le(\rho^2/16)\sum_g z'_g\le\rho/4\),
since each positive value is at least its group's \(h_j\).

Use \(z'=z\) at \(\mu+z\), and compare every \(z'\) with the
best original option at \(\beta\widetilde X(z)\). By \eqref{agg:average},
\[
 f_*(\mu+z)\ge\E f(\widetilde X(z))-\rho,\qquad
 f_*(\beta(\mu+z))\le\E f(\beta\widetilde X(z))+\beta\rho .
\]
Averaging over \(Z\) and applying \eqref{agg:compare} yields
\(S(f_*,Y)\ge S(f,X)-26\rho/\theta\).
For group costs \(\sigma_g=\sum_{i\in g}\sigma_i\), the caps
\(\widehat c_g=\E c_{I_g}\) suffice. The location bound above and
\(\sigma_g/\mu_g\le1/\rho\) give
\[
 \sum_g\sigma_g\widehat c_g
 \le\sum_g\frac{\sigma_g}{\mu_g}\sum_{i\in g}\mu_i c_i
       +\Delta/\rho
 \le\sum_i\sigma_i c_i+4\rho .
\]
The second inequality uses the class width \(\rho\) for the ratios
\(\sigma_i/\mu_i\) and \(\sum_i\mu_i\le3\).

\proofstep{Choosing caps and allocations together}
Let \(\mathcal D\) consist of zero and the supports of \(Y\) and
\(\beta Y\). Solve the rational linear program
\[
\begin{aligned}
 \max\quad&
  \theta^{-1}\sum_y\Pr(Y=y)(\beta u_y-u_{\beta y})
                 -\sum_g\sigma_g c_g\\
 \text{subject to}\quad&
  u_0=0,\quad u_z\ge0,\quad 0\le x_{zg}\le c_g\le1
              &&(z\in\mathcal D,\ g\in\mathcal G),\\
 &u_w\ge u_z+(w-z)\cdot x_z &&(w,z\in\mathcal D).
\end{aligned}
\]
The options \((x_z,z\cdot x_z-u_z)\) and exit realize utilities
\(u_z\) on \(\mathcal D\), with nonnegative prices by the constraint
at \(w=0\). Conversely any such group menu gives a feasible solution
by choosing a best option at each point. Apply the averaging
argument to a discounted optimum of \eqref{eq:cappedgoal}.
Since \(R_c(X)\le1\), the program attains at least
\(\Psi-\theta-26\rho/\theta-4\rho\).

On an actual report choose a best option at its group totals.
Give every item in \(g\) that option's allocation probability and
cap \(c_g\). The common menu ensures truthfulness and individual
rationality, and its cap cost is unchanged. By \eqref{agg:compare}
the loss in \(S\) from using the actual totals is at most
\(24\rho/\theta\). Thus revenue less cap cost is at least
\[
 \Psi-\theta-50\rho/\theta-4\rho\ge\Psi-\eta .
\]

\proofstep{Bit complexity}
There are \(a=\sum_j a_j\le97r\rho^{-2}A^{32s+8r}\) groups.
Enumerate the at most \(N=(1+A^6)^a\) possible vectors of
independent group highs and add the probabilities of discarded
vectors to the all-zero outcome. This gives
\(|\mathcal D|\le2N+1\). All grids use rational powers with
integer exponents, computed by multiplication and comparison.
Reading each marginal and sorting the resulting class descriptions
suffices to form the groups. The probabilities of joint outcomes
use a common denominator obtained by multiplying the group
denominators, so its bit length is bounded by their total bit
length. The grid parameters, the probabilities and the program
have encoding lengths polynomial in \(L,N,A\). Rational linear
programming and evaluation of the resulting menu take time
polynomial in these lengths. Rational delivery probabilities can
also be sampled in expected polynomial time by rejection from
uniform bits. Since \(\rho=\eta^2/1000\), the two choices of
\((r,s)\) give respectively
\[
 \log N\le
 \begin{cases}
 \exp(O(\eta^{-4}\log(2/\eta))) &\text{for arbitrary supports},\\
 (2(k+1)/\eta)^{O(k)} &\text{for at most \(k\) values per item}.
 \end{cases}
 \qedhere
\]
\end{proof}

%% file: failed.tex
\clearpage
\section{Failed Approaches}\label{app:failed}

We first tried to find an FPTAS. When a proposed algorithm lost
revenue, we asked whether the same example could rule out every
FPTAS. Often the example itself had a short optimal mechanism.
We describe where the two arguments diverged.

\subsection{Checking one item at a time}\label{app:oneitem}

Suppose we check truthfulness only when the buyer changes one
reported value. The seller can then set each low item's delivery
probability separately, up to the limit in~\eqref{eq:binary} for
that item. If utility is \emph{supermodular}, meaning that
\(u(S+i)-u(S)\) increases weakly as \(S\) grows with \(i\notin S\),
these limits also suffice for hiding any set of items. Indeed,
adding the hidden items one at a time only increases the available
utility increments. Could we always find such an optimum?

Consider four items with \((a_i,d_i,p_i)\) given by
\[
 (5,13,9/10),\qquad (5,8,4/5),\qquad (4,13,1/10),\qquad (9,7,3/5).
\]
We used one utility, one payment, and four delivery probabilities
for each of the 16 reports. In all three linear programs we kept
participation and the payment identity of Section~\ref{sec:model}.
The table lists the remaining restrictions on the reports.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Restrictions & Maximum expected revenue\\
\midrule
Reports differing in one value & \(1049819/26000\)\\
All pairs of reports & \(65608/1625\)\\
All pairs and supermodular utility & \(328022/8125\)\\
\bottomrule
\end{tabular}
\end{center}

For each entry we used Z3 and cvc5 over the rationals to check
feasibility at that revenue and infeasibility above it.
Checking only one item at a time overestimates revenue. Imposing
supermodularity loses revenue. We kept all joint deviations.

\subsection{Optimizing on a sample of reports}\label{app:empirical}

What if we keep every comparison but only among sampled types?
Let each of \(m\ge2\) items be worth \(1/(2m)\) or \(1\) with equal
probability. The seller earns \(m/2\) by posting a dollar per item.
This is optimal. In~\eqref{eq:revenue}, each \(y_i(S)\) has coefficient
\(1/(2m-1)\). Replacing it by \(u(S+i)-u(S)\) and collecting the
positive terms at each report gives at most
\(m\E u(S)/(2m-1)\), which the utility deduction covers.

For each sampled type \(S\), offer every high item for sure and each
low item with probability one half. Charge the full value of this
lottery to \(S\). Type \(S\) gets zero utility from her
own offer. Her utility from the offer for another sample \(B\) is
\[
 \left(1-\frac1{2m}\right)
 \left(\frac{|S\setminus B|}{2}-|B\setminus S|\right).
\]
For two independent samples, the expression in parentheses is a sum
of \(m\) independent terms of mean \(-1/8\), each in \([-1,1/2]\).
By \technique{Hoeffding's inequality} and a \technique{union bound},
among \(N\) samples the chance of any profitable switch is at most
\(N^2 e^{-m/72}\). The comparisons can share reports. Only the two
draws in each comparison need to be independent.

The expected price of a sampled type's own offer is \(m/2+1/8\).
Even if we earn zero whenever any comparison fails, the expected
sample optimum is at least \(m/2+1/8-mN^2e^{-m/72}\).
Thus a polynomial number of joint samples can leave a constant
additive overestimate. The missing comparisons include those with
a buyer who hides just one high value and gains almost half a dollar.

\subsection{Allowing every subset in a pricing rule}\label{app:coverage}

We tried a pricing rule that satisfies all the joint constraints
by construction. For each nonempty set \(A\),
choose a weight \(t_A\ge0\) with \(\sum_{A\ni i}t_A\le d_i\).
The buyer gives up \(t_A\) in utility as soon as one item in \(A\)
is high. This gives the \technique{weighted coverage} formula
\[
 u(S)=D_S-\sum_{A:\,A\cap S\ne\varnothing}t_A .
\]
The first high item in \(A\) bears the entire deduction. Hence
the utility increments are nondecreasing, and we can set each
\(y_i(S)\) equal to its single-item upper bound.

Even with a weight for every subset, we lose revenue on five
independent items each worth one or two dollars with equal
probability. Substitution in~\eqref{eq:revenue} gives five dollars
plus a gain of \(1-(1+j)2^{-j}\) per unit of weight on a set of
size \(j\). That unit uses \(j\) units of the available five.
The gain per unit used is largest at \(j=4\), where it is \(11/64\).
Putting weight \(1/4\) on each four-item set attains the resulting
bound of \(375/64\) dollars.

The seller can earn six dollars by offering any one item for two
dollars or all five for seven. A buyer with one high item buys it,
and a buyer with at least two high items takes all five, with
ties resolved as indicated. Thus even exact optimization over
the weights misses a simple deterministic menu.

\subsection{Computing just one row}\label{app:singlerow}

We also tried to retain all reports and compute only the entry
needed for a sale. We grouped items and recorded how many in each
group were high. We then allowed weighted sums, different orders
of reading the items, and rules that choose the next item after
seeing the preceding values. Each restriction raises a separate
question. If two items must be distinguished, unequal weights
can distinguish them. Even if a sum takes exponentially many
values, a program can compute it and compare it with a threshold
without storing a table of all its values.

A different attempt updated every row of the table simultaneously.
Although a single update had a short description, its value for
one report depended on entries throughout the previous table.
Recursively computing those entries saved space while still
visiting exponentially many reports. Neither difficulty rules out
a different program for the same sale.

\subsection{Reading a hard answer at a rare report}\label{app:rarereport}

Could every near-optimal mechanism be forced to reveal a particular
delivery probability on a specified report? Take an optimal
mechanism and any set of reports of total probability \(\delta\).
On those reports give every high item for sure and withhold every
low item. Adjust the payment by the change in value to the
reporting type. Her utility stays fixed.

No other type gains from choosing the modified offer. Any extra
delivery is charged at the high value and any canceled delivery
is refunded at the low value. The expected revenue loss is at most
\(\delta\sum_i a_i\le\delta R\), since the seller can always
charge the sum of the low values for the whole collection.
Thus the allocation on all these reports can be fixed in advance
at relative cost at most \(\delta\). This is why
Section~\ref{sec:clique} chooses the hidden items separately for
each report.

\clearpage
\subsection{Putting the graph in a proposed allocation}\label{app:given}

Our first clique construction gave the seller an allocation
rule and asked how much the seller could charge while keeping
that rule. The rule read the graph. Just as in~\eqref{eq:increment},
hiding items from a clique made a quadratic term negative.
This could make it costly to repair the prices.

But the values in that construction were independent fair draws
from \(\{0,1\}\) for every graph. The bookseller's rule on the
first page earned the entire expected value on every one of
these instances. The seller could ignore the proposed allocation.

We had to put the graph in the distributions that the seller
actually receives as input. Appendix~\ref{sec:program} shows how
the differences between item values let a deviation depend on
individual bits of a report. The five-cycles in
Section~\ref{sec:clique} then let us compare all choices of
delivery probabilities, and Section~\ref{sec:comparison} accounts
for the seller's freedom to change utilities as well.

\subsection{Using one more item to set the utility bound}\label{app:oneextra}

Even with the graph in the distributions we needed the utility
bound in~\eqref{eq:band}. We first tried adding a single item
with many possible values. For each fixed report on the original
items, the seller would post a price for the extra item. We
would then set each original item's delivery probability as high
as its individual incentive constraint allowed. The buyer could
change both reports in the same deviation.

For example, consider two consecutive values \(v-1,v\) of the
extra item. Suppose the buyer gets zero utility at both values
when item \(i\) is low, and the seller withholds the extra item
at the report \((\text{low},v)\). If \(i\) is high, suppose the
utilities at the two values are zero and one, respectively.
At \(v\) the individual constraint allows \(d_i x_i=1\) at the
low report, provided \(d_i\ge1\). But a buyer of type
\((\text{high},v-1)\) can report \((\text{low},v)\).
She loses nothing from overstating the value of the withheld
item and gains one from hiding the high value of \(i\).
Appendix~\ref{sec:layer} uses two groups of two-point items
and checks the comparisons across counts.

\subsection{Estimating revenue by sampling payments}\label{app:paymentsamples}

Once the two cases gave different optimal revenues, we still had
to tell them apart from the output of the algorithm. Averaging
payments would work with a polynomial bound on their magnitude.
Participation only bounds the expected payment from above.
For instance, the seller can replace a charge of one dollar by
a charge of \(2^m\) dollars with probability \(2^{-m}\) and zero
otherwise. Every type's expected utility from the offer stays
the same. With high probability a polynomial number of draws
shows no charge at all.

Our attempt to bound the number of possible deliveries on each
report left the problem of payments open. In Lemma~\ref{lem:readout}
the observed quantity is a sum of low values of delivered items.
We bound it on every draw and use the change in values across
successive instances to recover revenue.